\documentclass[11pt]{article}
\usepackage[a4paper,margin=24mm]{geometry}
\usepackage[english]{babel}
\usepackage[T1]{fontenc}
\usepackage{iftex}
\ifXeTeX
\DeclareFontShape{T1}{lmr}{m}{it}{<->ec-lmri10}{}
\fi
\usepackage[cmex10]{amsmath}
\usepackage{amssymb,amsthm,mathtools}
\DeclareFontShape{OMX}{cmex}{m}{n}{<->cmex10}{}
\usepackage{booktabs,longtable,array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{needspace,etoolbox}
\usepackage[hidelinks]{hyperref}
\usepackage{xurl}
\newcommand{\DocumentShortTitle}{Generation and indexing near functional digraphs}
\makeatletter
\def\ps@research{%
  \def\@oddhead{\small\itshape\DocumentShortTitle\hfil\upshape\leftmark}%
  \let\@evenhead\@oddhead
  \def\@oddfoot{\hfil\thepage\hfil}%
  \let\@evenfoot\@oddfoot
  \let\@mkboth\markboth}
\renewcommand{\sectionmark}[1]{\markboth{\thesection}{}}
\makeatother
\newcolumntype{P}[1]{>{\raggedright\arraybackslash}p{#1}}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\theoremstyle{remark}

\pretocmd{\section}{\Needspace{6\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{5\baselineskip}}{}{}
\pretocmd{\paragraph}{\Needspace{4\baselineskip}}{}{}
\BeforeBeginEnvironment{theorem}{\Needspace{6\baselineskip}}
\BeforeBeginEnvironment{lemma}{\Needspace{5\baselineskip}}
\BeforeBeginEnvironment{proposition}{\Needspace{5\baselineskip}}
\BeforeBeginEnvironment{corollary}{\Needspace{5\baselineskip}}
\BeforeBeginEnvironment{proof}{\Needspace{4\baselineskip}}
\hypersetup{pdfauthor={Nuutti Kuosa},pdftitle={Generation and indexing near functional digraphs},pdfsubject={Exact excess, implicit weighted alphabets, and complete backgrounds}}
\newcommand{\suppref}[1]{\ref*{#1}}
\input{assembled_main/external_labels.tex}
\title{Generation and indexing near functional digraphs\\[1ex]
\large Exact excess, implicit weighted alphabets, and complete backgrounds}
\author{Nuutti Kuosa}
\date{30 November 2026}

\begin{document}
\maketitle
\begin{abstract}
We examine generation and direct indexing of unlabelled graphs close to
partial functions, in response to research directions of Defrain, Porreca
and Timofeeva. Earlier iterator and string algorithms answer part of the
functional-digraph programme. For exact directed branching excess $k$,
we give a deterministic generator with full delay
$O_k(n\log^3(n+2))$ and
$O_k(n\log^2(n+2))$ working words, allowing both input degree caps and
optional loop exclusion, for the possibly disconnected class.
A quadratic-delay, linear-space construction also permits connectedness.
Finite kernel actions and implicit weighted alphabets give counting,
ranking and unranking with polynomial degrees independent of $k$.
The undirected extension permits arbitrary tree and unicyclic components
under the sum of positive component excesses; a weighted bracelet oracle
handles reflection symmetries without enumerating its alphabet.

We derive same-class baselines from earlier generation and indexing
methods, including quadratic-delay generation with linear space
for the possibly disconnected class, and
identify the additional arguments needed for the sharper bounds.
Two established deterministic string data structures support the same
generation bound. A reorganized evaluation of an older bracelet
recurrence also matches the sparse oracle's numerical budget,
conditionally on a correct counting interpretation of its states.
The limitations identified for that recurrence's stated interface
do not exclude other polynomial counting adaptations.
We give explicit bit costs, distinguish classical ingredients from the
quantitative compositions established here, and state the remaining
representation and algorithmic boundaries. Historical priority of the
combined results is not asserted. Complete proofs and detailed source
comparisons are provided in a separate technical companion.
The main paper also states linear-bit functional generation, constant-amortized
maintenance of outgoing-target arrays, and the equality class of the
stated $4k$ reduction bound. An expanded literature review explains which
original questions are already answered by earlier work, which answers
require a further deduction, and what remains to be established.

\end{abstract}
\clearpage
\setcounter{tocdepth}{2}
\tableofcontents
\medskip
\noindent\textbf{Reading the two documents.}
This paper states the graph classes, computational contracts, main results,
proof ideas and literature comparisons. The separate \emph{Technical
appendices}, available as
\href{https://hexagonmath.org/2611.01504}{hexagon:2611.01504},
contain the complete proofs and cost ledgers. References
prefixed S-A through S-H identify that companion; ordinary numbered
references identify this paper. Each document has its own bibliography.
\clearpage
\section{Questions, conventions and contributions}
\label{sec:compact-introduction}

A functional digraph is a finite directed graph in which every vertex has
exactly one outgoing arc. Each weakly connected component consists of a
directed cycle with rooted trees directed towards its vertices. This
description makes isomorphism testing and counting natural, but it does
not by itself give an efficient listing of the isomorphism classes.
An algorithm must also avoid repetitions, find a next object without a
long unsuccessful search, and account for the size of the objects it
maintains or prints.

Defrain, Porreca and Timofeeva (DPT) give quadratic-delay, linear-space
generation algorithms and suggest four directions for further work:
smaller delay, constant amortized time, restrictions on cycles or tree
heights, and graph classes beyond uniform outdegree one
\cite{DPT2024}. We use these directions to organize a response. The main
quantitative analyses supplied here concern graphs that depart from partial
functions by a prescribed amount, and direct access to isomorphism
classes without generating all preceding objects. The technical
appendices provide the complete arguments and the more specialized
variants \cite{KuosaFunctionalDigraphsTechnical2026}. The main text retains the hypotheses, proof ideas and examples
needed to understand what the results actually say.

There are three distinct kinds of statement in this response. Some
answers are explicitly present in older literature. Others are
consequences obtained here by combining published tools. Finally, some
require the graph-specific constructions and cost analyses given in the
appendices. This distinction concerns the evidence for a claim, not the
intentions or knowledge of earlier authors. In particular, failure to
locate an earlier statement does not establish historical priority.

We use the labels \emph{E4} for the exact-excess generation results
and \emph{E6} for the parameterized indexing results, so that the main
text and technical companion use the same names. These are labels for
the two constructions studied here, not questions numbered by DPT.

\subsection{Objects and computational contracts}
\label{sec:compact-conventions}

For each algorithm, its \emph{computational contract} specifies the graph
class, output representation and order, time and space model, and the
costs of initialization and termination. Comparing these requirements
prevents a fast visit to a compact code from being confused with
printing a complete graph.

Graphs are unlabelled: two outputs represent the same object exactly
when a vertex bijection preserves the arcs or edges. An input to a
ranking algorithm may nevertheless be a labelled adjacency description;
the algorithm must assign the same rank after any relabelling. Directed
graphs are simple in the sense that parallel arcs are excluded; loops
may be allowed or forbidden as stated. A loop contributes one to both
indegree and outdegree. Connectedness for directed graphs means weak
connectedness. Undirected input graphs are simple and loopless, although
intermediate kernels may have loops and parallel edges.

A \emph{canonical representation} assigns the same encoded object
exactly when the inputs are isomorphic. Canonization computes such a representation; it
need not preserve the vertex names supplied with the input. This is
what makes a canonical parent or a numerical graph rank independent
of a particular labelling.

The directed parameter is the \emph{branching excess}
\[
 e_+(G)=\sum_{v\in V(G)}\max\{d^+(v)-1,0\}.
\]
Thus $e_+(G)=0$ means a partial function: sinks are allowed. Choosing one
outgoing arc at each nonsink leaves exactly $e_+(G)$ additional arcs.
This is a measure of total branching, not a maximum-degree bound. For
example, a graph with outdegree two at every vertex has $e_+(G)=n$;
a theorem for fixed excess does not give a polynomial-delay result for
that entire degree class.

For the undirected application we instead use
\[
 \kappa(G)=\sum_{C\text{ component of }G}
                  \max\{|E(C)|-|V(C)|,0\}.
\]
Trees and unicyclic components contribute zero. They cannot cancel the
positive contributions of other components. The net quantity
$|E(G)|-|V(G)|$ has a different meaning: arbitrarily many tree
components could offset an arbitrarily complicated positive-excess
component. The bounded-kernel argument below therefore uses $\kappa$,
not net excess.

\emph{Full delay} includes initialization, every interval between two
outputs, and the time needed to report exhaustion after the last output.
It also covers an empty output class. Unless explicitly separated,
preprocessing belongs to the first gap. Generation bounds use ordinary
words of $\Theta(\log(n+2))$ bits. Parameter-dependent masks are charged
by their actual word lengths. For fixed branching excess, an adjacency
list has $O_k(n)$ entries; materializing a complete output therefore fits
a linear delay, but not a constant-time visit convention.

The notation $O_k(f(n))$ allows the hidden constant to depend on $k$,
but not on $n$. In a bound $F(k)n^c$, the exponent $c$ is independent
of $k$. Thus the cost of handling the bounded core may be large in the
parameter while the dependence on graph size remains uniformly
polynomial.

\emph{Constant amortized time} (CAT) means $O(n+M)$ total work for $M$
visits under a stated representation. Exposing a mutable current code and copying an entire
graph are different operations. Likewise, a CAT analysis alone gives
no worst-case bound on an individual gap. These distinctions are
especially important when an iterator is used inside another iterator.

Counting, ranking and unranking use bit complexity. A ranking order must
be specified: a canonical kernel-decoration order need not be the
lexicographic order of adjacency arrays or the order of a particular
generator. For each size and parameter class, rank is a bijection to
$\{0,\ldots,C-1\}$, where $C$ is the class count, and unrank is its inverse. All indexing tables below
charge fresh preprocessing; the original input-reading cost is charged
separately. This matters for arbitrarily long binary encodings of degree
bounds or invalid ranks.

\subsection{What answers the original directions?}
\label{resp:questions}

The following map distinguishes an answer to an original direction from
a broader extension. DPT's conclusion does not number these directions;
Q1--Q4 are labels used here.

\begin{center}
\small
\begin{tabular}{@{}P{.17\textwidth}P{.76\textwidth}@{}}
\toprule
Direction & Response and its scope \\
\midrule
Q1: smaller delay & Linear full delay and linear working words are
available for functional digraphs. A short derivation uses older
substring minimum-rotation machinery; the appendices also give direct
candidate-test analyses. The representation and listing order must be
stated.\\[1ex]
Q2: CAT & Broad CAT generation of mapping patterns has an explicit
older antecedent. A word-code implementation does not automatically
maintain every adjacency-array entry in CAT. Theorem~\ref{thm:main-functional-array}
states that stronger mutable-array contract for all functional digraphs;
copying the array remains a separate linear cost.\\[1ex]
Q3: restrictions & Exact cycle length and maximum distance to the cycle,
and certain simultaneous global resources, admit uniform linear-delay
constructions. An arbitrary component predicate has a separate
preprocessing contract. Uniform CAT under all input restrictions remains
a stronger question.\\[1ex]
Q4: extensions & Earlier frameworks already yield exact-excess generation
with quadratic delay and linear space after a short
positive-core/background specialization. The additional comparisons
are connected quadratic and disconnected nearly linear generation. Kernel-decoration indexing is derived with a
parameter-independent polynomial degree. The undirected $\kappa$ application is an additional consequence,
not an explicitly undirected question posed by DPT.\\
\bottomrule
\end{tabular}
\end{center}

Section~\ref{sec:main-literature} develops this map source by source.
It distinguishes an explicit earlier graph-generation result from a
consequence that needs an additional composition argument, and separates
literature available before DPT from later work. In particular, a
constant-amortized iterator does not by itself prove a worst-case delay
bound, and intersecting restricted generators by filtering may create
arbitrarily long gaps.

Section~\ref{sec:main-functional-results} states three complementary
consequences with their complete output contracts: linear-bit functional
generation, constant-amortized maintenance of an actual target array,
and the equality cases of a specified finite-root reduction. The
in-place string routine used by a subordinate fixed-tree-multiset
corollary is a supporting tool, not a separate novelty claim.

The main quantitative contributions are the following. The generation
construction makes exact size, exact branching excess, canonical parent
selection and output-free gaps compatible. Its nearly linear variant
uses shared descriptions of many local tree edits and then restores
all zero-excess components. The indexing construction combines finite
kernel symmetries with implicit weighted alphabets, including reversal
symmetries and an arbitrary tree/unicyclic background. The useful claim
is the complete set of interfaces and explicit bit bounds. Neither
canonical augmentation nor Burnside counting nor prefix-count
unranking is presented as a new general principle.

The local audit of DPT's proofs is recorded in
Appendix~\suppref{resp:repairs}. It repairs some proof passages and clarifies
orders and directions of transformations; it gives no counterexample
to DPT's main quadratic-delay theorem.
Section~\ref{sec:main-literature} gives the literature comparison;
Appendix~\suppref{sec:literature-answer-map} retains the longer source audit. In particular,
the original bibliography omits the earlier mapping-pattern generation
line, so the broad introduction claim needs a narrower reading;
that bibliographic issue does not invalidate DPT's delay theorem.
Appendix~\suppref{sec:compact-later-literature} covers later citing work.

\section{Earlier literature and the questions it already answers}
\label{sec:main-literature}

The questions in DPT connect several established subjects: generation of
rooted trees, cyclic words, recursive combinatorial classes, and graph
generation under symmetry. Their connection is algorithmic as well as
structural. This matters when assessing both the original paper and the
present response. An older algorithm may answer a broad question without
having the precise representation or space guarantee considered here.
Conversely, an older general method may imply a stronger answer after a
short specialization, even when its authors did not state the graph
application explicitly.

We therefore distinguish three kinds of evidence throughout this section.
An \emph{explicit antecedent} treats the relevant objects and task in an
earlier source. A \emph{derived answer} is a consequence whose application
and cost accounting are supplied in this work. A \emph{remaining question}
is not settled by the statements and derivations compared here. Calling a
question remaining is a limit of the comparison, not proof that no answer
exists elsewhere. In particular, ``derived here'' does not establish that
the derivation was historically unavailable.

DPT's conclusion asks whether its quadratic delay can be reduced,
whether constant amortized time is possible, how to restrict cycle
lengths or tree heights, and how to extend generation beyond uniform
outdegree one \cite[Section~5]{DPT2024}. These are Q1--Q4 in this note.
Counting and numerical ranking are additional questions developed here;
they should not be presented as questions that DPT explicitly posed.

\subsection{Mapping patterns were already an algorithmic subject}

Let $\mathcal T$ denote the unlabelled rooted trees, with a tree's number
of vertices as its weight. A connected functional digraph is a cyclic
sequence of these trees, and an arbitrary functional digraph is a
multiset of connected ones. Thus the relevant specification is
\[
 \mathcal F=\operatorname{MSET}\bigl(\operatorname{Cyc}(\mathcal T)\bigr).
\]
The cycle construction identifies rotations only. Identifying reversal
would instead lose distinct directed cyclic orders. The multiset
construction must allow repeated components, and the total weight is
the total number of graph vertices, rather than the number of letters
in a cycle.

Mart\'inez--Molinero's June 2003 report explicitly includes mapping
patterns under this specification \cite[Table~2, p.~5]{MM2003}. Its
weighted cycle algorithm, the subsequent published chapter, and the
generic iteration framework concern generation rather than only
generating functions \cite{MM2004,MMGeneric2003,MM2005}. The cycle
construction combines component choices with fixed-content necklaces:
equal component objects become equal symbols, and a necklace describes
their cyclic placement. The model is consequently directly relevant to
unlabelled functional digraphs, including unequal tree sizes and repeated
tree types. ``Mapping patterns'' is another name for the same
isomorphism classes, not a nearby labelled counting problem.

This history changes the interpretation of Q2. Constant-amortized-time
iteration of mapping patterns has a substantive algorithmic antecedent.
It should not be advertised as an unexplored problem merely because the
older paper uses different terminology. The same antecedent also makes
the broad suggestion in DPT's introduction that efficient generation of
this class had not been considered too strong
\cite[Section~1]{DPT2024}. The inspected DPT bibliography cites tree
generation, rotation algorithms and canonical graph generation, but
omits the Mart\'inez--Molinero line. This is a documented omission; it
does not establish what the authors knew, nor invalidate the proof of
their stated delay bound.

There is still a real cost-model comparison to make. Section~2.2 of the
2003 generic report excludes count-table preparation and construction
of the initial iterator state from its iteration accounting
\cite{MMGeneric2003}. Molinero's thesis discusses conventional
representations, a first-object term, and cycle states built from
component pools and ordering words
\cite[pp.~131--132, 137--140, 144--146]{Molinero2005}. These details
prevent two opposite shortcuts. One cannot import an ordinary-word,
full-delay and workspace theorem solely from the term CAT; one also
cannot assume that an older nested iterator must physically reconstruct
every component at every visit. Copyable states and incremental
component updates are already part of that literature. Our detailed
comparison uses the inspected report and thesis versions; it does not
transfer their page references or cost conventions to the 2005 journal
version without checking that version's full text.

\subsection{Q1: linear delay follows from older string operations}

There are two useful derived comparisons with DPT. First, older
specialized iterators already yield a quadratic-delay composition. A
forest of total size $s$ can be represented by a rooted tree of size
$s+1$ with an auxiliary root removed. Beyer--Hedetniemi's level-sequence
tree generator gives such forests with linear-size current state and
linear worst-case updates; its successor is also reproduced by Wright
et al. \cite{BH1980}\cite[Section~3, p.~541]{WROM1986}. The distinct
tree types in one forest form an explicit alphabet of at most $s$
symbols. The Sawada--Williams fixed-content rule uses at most $s$
linear-cost necklace tests for a successor
\cite[Equation~(2) of the author version]{SW2021}. This gives $O(s^2)$ full delay for the
connected component iterator after its initialization and termination
are accounted for.

Taking nondecreasing tuples of component iterators and products over
component sizes then gives arbitrary graphs. If there are $r_s$
components of size $s$, a carry and reset costs at most a constant times
$\sum_s r_s s^2\le n^2$, while $\sum_s r_s s=n$ bounds the stored state.
This supplies an $O(n^2)$-delay, $O(n)$-word route from pre-DPT tools.
The composition and this accounting are proved here; we do not attribute
the combined graph theorem to a publication that does not state it.
It also uses its own listing order.

Second, DPT's own candidate scan can be accelerated using Kociumaka's
substring index. On a polynomially bounded integer alphabet, that index
has deterministic linear preprocessing and linear word space. A word
specified as the concatenation of $h$ substrings can be compared in
$O(h)$ time, and its minimum rotation can be found in $O(h^2)$ time
\cite[CPM version, Theorem~1, Observation~18 and Theorem~23]{Koc2016}. The useful
feature is that the substrings need not be copied.

For example, merging adjacent rooted-tree codes $A$ and $B$ replaces
$A$'s root-size header by $|A|+|B|$, followed by the rest of $A$ and
the entire code of $B$, including $B$'s own root-size header.
The unchanged parts of the component code remain substrings of
the original text. A candidate, and the code obtained by undoing its
proposed parent step, therefore require only a constant number of
fragments. Append all needed size headers to one linear-length text and
build one index. The $O(n)$ candidate tests then cost $O(1)$ each, after
the shared $O(n)$ preparation. Materialize only the accepted result.
Periodicity is handled by comparing with a returned minimum rotation,
not by requiring its starting position to be unique.

This gives a precise answer to Q1: $O(n)$ full delay and $O(n)$ working
words can be derived while retaining DPT's original child order.
Parent and sibling queries, the disconnected component product, and
the final unsuccessful search are included in the derivation. Neither
DPT nor Kociumaka is claimed to state this combined theorem. Its short
dependence on established string machinery also means that the broad
linear-word bound should not carry the principal novelty claim of this
response.

The linear-\emph{bit} result has a different obligation. Succinct
representations of functions and functional-graph labels are older
topics \cite{Munro2012,Konyagin2016}; Navarro--Sadakane supply the static
balanced-parenthesis navigation and linear-bit construction workspace
used here \cite[Theorem~1.1, Table~I and Section~5.3]{NS2014}.
Our compact generation result accounts for the entire live state,
including temporary indices, current components and traversal metadata.
It exposes a packed representation or streams targets with freshly
assigned names. It does not store an ordinary $n$-word target array in
$O(n)$ bits. This simultaneous generation contract, rather than a new
succinct-tree primitive, is the relevant candidate contribution.
The separate in-place necklace support is narrower still: its
constant-workspace prefix scan can be derived from Rytter's KMP
techniques \cite{Rytter2003}. It provides support for a specified
iterator, without a general string-algorithm priority claim.

The full cool-lex comparison also distinguishes different output tasks.
For necklaces of length $K$, the inspected Sawada--Williams author
versions give a quadratic-time
direct necklace successor and a recursive $O(K)$-amortized necklace
implementation \cite{SW2021,SW2023}. On distinct sorted content, the
displayed recursive implementation performs $\Theta(K^2)$ work before
its first visit and has $\Theta(K)$ live call frames. The Algorithmica
author manuscript also gives iterative universal-cycle-symbol and
multiset-permutation algorithms, which
do not supply a next-necklace bound. Appendix~\suppref{sec:inplace-necklaces}
gives the source-version locators and the explicit first-gap family.
This resolves the direct comparison with those implementations, not
the possibility of a further adaptation or historical priority of our
full-delay, constant-auxiliary-word support.

\subsection{Q2: what a constant-time visit actually exposes}

The old mapping-pattern antecedent answers the broad CAT direction, but
an output convention remains essential. If each visit copies all $n$
entries of an adjacency array, the copying alone costs $\Omega(n)$.
A visit exposing a mutable current representation has a different
cost. Even then, maintaining a word that encodes components is not the
same operation as updating every outgoing target in a physical array.
The latter requires an analysis of changes to the graph itself.

Classical word--cycle correspondences explain why a code-level CAT
construction is natural. Lyndon factorization identifies words with
multisets of primitive cycles; repetition exponents recover general
cycles \cite{DK1982,Steinhardt2010}. Applied to weighted tree letters,
this supplies a representation of arbitrary functional digraphs by
finitely many words, with the repetition exponent recorded separately.
It is the basis of the count-free word-code composition in this work.
The identity is classical; its implementation must still pay for
initializing forests, resetting factors and handling repeated copies.

A two-letter example shows why the physical-array analysis is separate.
For $a<b$, the Lyndon factorization of $ab$ has one factor and describes
one component with two cycle vertices. The factorization of $ba$ has
the two factors $b$ and $a$, describing two components with one cycle
vertex each. The same attached tree occurrences are present in both
cases, but their root targets must be rewired. It also follows that
restricting an all-class traversal to connected outputs is a filtering
problem: the representation does not preserve component count.

Our actual-array CAT result charges those rewiring operations, the
initialization over all forest contents, and the expansion over
repetition exponents. Its additional string ingredient is the
all-rotation Lyndon-factorization analysis of Badkobeh and coauthors
\cite{BBK2024,BBIK2026}. That ingredient is credited as a published
result, not presented as a new factorization theorem. The resulting
contract gives total work $O(n+F_n)$ for all functional graphs and
$O(n+P_n)$ for all partial functions, where $F_n$ and $P_n$ count the
respective isomorphism classes. Both have linear full delay and linear
working words while exposing one mutable target array. This neither
makes copying free nor proves connected-only CAT by discarding visits.

The chronology matters. The inspected preprint of the all-rotation
factorization appeared on 24 June 2024, after the May 2024 DPT manuscript;
its extended journal treatment appeared in 2026
\cite{BBK2024,BBIK2026}. It is a later available ingredient, not an
omission from that original manuscript's bibliography. By contrast,
the mapping-pattern iteration line was available two decades earlier.
Historical priority of our complete mutable-array composition remains
unestablished: the stronger contract is proved here, but an older
framework might admit an implementation with the same guarantees.

\subsection{Q3: restrictions have old ingredients and direct subclasses}

Height and degree restrictions on trees are not new. Li's thesis treats
exact heights and height bounds in Section~3.4 and bounds on the number
of children in Section~3.5; the Li--Ruskey published account describes
these extensions \cite{Li1996,LR1999}. The child-bound construction
uses a jump to an appropriate ancestor, rather than simply rejecting
outputs of an unrestricted iterator. Fixed-density necklace generation
also has explicit CAT algorithms
\cite[Theorem~4.7]{RS1999}\cite{SW2013}.

One graph subclass follows immediately. A connected functional graph
with cycle length $K$ and depth at most one is a cycle of rooted stars
of sizes $s_1,\ldots,s_K$. Encode it by
\[
             10^{s_1-1}10^{s_2-1}\cdots10^{s_K-1}.
\]
This is a binary necklace of length $n$ and density $K$: each one marks
a cycle vertex, and the following zeros count its incoming leaves.
For star sizes $1,2,3$ the word is $110100$. Starting at any one
recovers the star sequence up to rotation. Consequently the old
fixed-density algorithms give code-level CAT for this graph subclass.
When $n=K$ it is a pure cycle of depth zero; otherwise its exact maximum
depth is one. This graph application is our direct deduction, not a
graph theorem explicitly stated in the necklace sources.

For general heights, a component's depth is the maximum distance to its
cycle, hence the maximum of its attached-tree heights. Prescribing that
maximum does not require every attached tree to attain it. The
input-uniform constructions in this work combine exact size, cycle
length and maximum depth, and certain global resources, by testing
whether a partial choice has any completion. This last step is
essential: two efficient generators for separate restrictions cannot
simply be intersected by rejection while retaining their delay bounds.
There may be long intervals of rejected objects.

The conclusions therefore have different strengths. Earlier tree and
necklace results supply explicit algorithms for important ingredients
and special cases. Our linear-full-delay constructions supply the
stated simultaneous combinations, including their empty-class and
restart costs. An arbitrary common component predicate $P(\ell,h)$
has a separate preprocessing contract. Assume a read-only predicate
grid or constant-time membership oracle. For targets at most $N$, the
construction pays $O(N^2)$ preprocessing and stores $O(N)$ shared
words, in addition to the predicate input and $O(n)$ local iterator
words; shared-index words have $\Theta(\log(N+2))$ bits. This permits
the common predicate and an optional exact global maximum depth.
A separate linear-full-delay construction prescribes size $n$, total
cyclic vertices $K$, component count $m$ and global maximum depth $H$.
The same bound for an arbitrary $P$ combined with all these resources
is not proved. A uniform CAT guarantee under all such input restrictions
is likewise not established by this comparison.

\subsection{Q4: extension beyond functions and the role of exact excess}

General isomorph-free generation and reverse search long predate the
present problem \cite{McKay1998,avis96}. Nakano--Uno's rooted-tree
family is a particularly close example: deleting the rightmost leaf
of the canonical left-heavy embedding defines its parent. Their
Theorem~1 gives linear space and constant amortized time for trees with
\emph{at most} $n$ vertices, outputting changes rather than complete
copies \cite[Sections~3--4, Theorem~1, p.~7]{NakanoUno2003}.
This credits an explicit earlier tree-generation construction; it is
not a theorem for exact-excess digraphs or for their simultaneous
class restrictions. Ramon--Nijssen provide a
particularly useful comparison through polynomial-delay enumeration of
monotone classes under suitable group actions
\cite[Theorem~1 and Section~5.1]{RN2009}. On a fixed vertex set, consider
ordered pairs as possible arcs and relabellings as the group action.
The property $d^+(v)\le2$ survives deletion, and each arc has support
of size at most two. Their framework consequently gives a directed
polynomial-delay specialization, but may retain exponentially many
previously generated objects. This is a meaningful earlier response
to the extension direction, with a different space guarantee.

There is also a direct exact-excess specialization: first fix the
intrinsic set of arcs leaving branching vertices and then add only
arcs at zero-outdegree vertices. Its inverse reductions commute and
preserve exact excess. The seed has parameter-bounded support, so
root preparation is finite-parameter work. A canonical-parent variant
of this same scheme gives cubic full delay and linear working space.
A stronger short construction deletes ordinary sources and suppresses
legal ordinary vertices on the positive-component part, then emits
its nonempty zero-excess background fibres. A loose $7k$ root bound
and $O_k(n)$ inverse trials give quadratic full delay and linear space.
Section~\ref{sec:main-e4-contract-comparison} proves and compares these
deductions. The remaining E4 distinctions are the connected quadratic
case and the disconnected nearly linear bound.
Consequently, failure of arbitrary arc deletion to preserve an
equality constraint is not a general obstruction to applying the
older frameworks: the augmentation schema can be changed.

Exact outdegree two is not the same condition: deleting an arc can
violate it. A level-order traversal of the monotone class can pass
exponentially many functional classes before reaching the required
arc count, so filtering that schedule does not prove an exact-degree
delay bound. This is an obstruction to the proposed derivation, not
an impossibility theorem for other algorithms.

The present parameterized direction instead fixes
$e_+(G)=\sum_v\max(d^+(v)-1,0)$. It requires reductions and extensions
that preserve exact excess and the permitted class, together with a
traversal whose represented states have the target size. Canonical
parents alone do not establish a bound on the time spent between
outputs. The projected search and the composition with nonempty
zero-excess background families supply this additional compatibility.
Alternating-output scheduling is itself an older idea
\cite{Uno2003}; persistent strings and their dynamic-tree-isomorphism
applications are also established tools \cite{MSU1997,GKKLS2016}.
Our nearly linear analysis uses them for a batch of local changes,
including the source leaf actually selected by the child's parent rule.
The claim concerns this graph-level construction and its resources,
not a new general canonical-generation or dynamic-tree principle.

This answer remains parameterized. If every vertex has outdegree
$d\ge2$, then $e_+=(d-1)n$. In particular, uniform outdegree two has
$k=n$, so a bound $F(k)n^c$ need not be polynomial in $n$ on that
whole class. The nearly linear construction also does not settle
the connected version under the same bound; the connected contract
retains the separate quadratic-delay analysis.

The equality classification has a related but narrower historical
boundary. Finite phylogenetic generators already use degree balance
and suppression to bound a core in terms of reticulation number;
the relevant literature includes cyclic as well as acyclic generators
\cite[Lemma~9]{KS2014}\cite[Section~3]{CycleKiller2012}
\cite[Lemma~4.2]{KLM2023}. Reversing arcs in our extremal objects and
suppressing all $(1,1)$ vertices in the multigraph category recovers
the familiar binary balance with $3k$ vertices and $4k$ arcs. Neither
that arithmetic nor the bounded-core idea is a new contribution.

What needs an additional argument is equality for the particular
simple-digraph reductions, where a vertex $p\to v\to b$ cannot be
suppressed if $p\to b$ is already present. This collision condition
forces a specific structure in every extremal object. The full
classification extracts a functional graph $F$ on $k$ anchors with
indegree at most two; at an anchor $a$, exactly $2-d^-_F(a)$ copies of
the gadget $p\to v\to b\to a$, $p\to b$, are attached. This describes
all equality cases, not just a sharp example. The appropriate residual
claim is a reduction-specific characterization and inverse construction,
not an optimal kernel over all possible reductions. Its connection to
strict-binary mappings uses classical enumeration recorded by
Cloutier--Holden \cite{CloutierHolden2010}. Permutations of identical
gadgets must be included when transferring labelled counts; the
unlabelled bijection alone does not identify the two automorphism groups.

The local parallel pair is already the named level-1 generator $G^1$
of Gambette--Berry--Paul \cite[Section~2.1, Proposition~2.3]{GBP2009}.
Indeed, the whole reversed and suppressed equality class is obtained
by replacing each outdegree-zero vertex of a reversed strict-binary
mapping by $G^1$; before reversal, every indegree is zero or two.
Known generator constructions also subdivide parallel edges to recover
simplicity \cite[Section~4, before Observation~4.1]{KLM2023}.
The equality proof must establish that our collision-sensitive
reductions force this replacement everywhere; it does not introduce
a new generator family. Named one-component or simplicial networks,
including the recent DUP-tree bijection, concern rooted acyclic graphs
without parallel arcs and do not directly identify this rootless class
\cite[Sections~1--3]{Zhang2026DUP}. The residual historical comparison
remains open.

\subsection{Indexing: classical components and the complete graph contract}

Counting all classes and counting those preceding a specified class are
different tasks. A CAT iterator may still take exponential time to reach
a distant numerical rank. Conversely, an index can use considerably
more space than a small-space generator. The order and the bit costs
of large counts must therefore be explicit.
The multikernels, decoration slots, grades and ordinal tokens used below
are defined in Sections~\ref{sec:main-index-classes}--\ref{sec:main-index-alphabets}.

The route from completion counts to rank and unrank is classical
enumerative coding: sum the counts of first-difference prefix blocks,
and use cumulative counts to locate the next symbol on unranking
\cite[Propositions~1--2]{cover73}
\cite[Theorems~9--10]{Kagey2024}. The relevant symmetry reduction is
also established. Gr\"uner--Laue--Meringer's homomorphism principle
splits a group action into stabilizer actions on fibres; Gr\"uner's
later treatment includes transport to a chosen representative
\cite[Section~2]{glm97}
\cite[Satz~4.0.1 and Section~4.1]{gruner99}. Here the fibres record
which decoration slots have equal letters and the relative order of
their distinct values. A stabilizer then only permutes equal
occurrences, so the remaining task is to choose increasing letters in
ordinal intervals with the required total weight.

This explains the uniform polynomial exponent without introducing a
new group-action principle. A segment containing $b$ letters of one
weight contributes $\binom{b}{r}$ choices for $r$ increasing distinct
values. A budget dynamic program processes these segments, and
sequential convolution combines letter types. It does not run over
one independent weight coordinate for every slot. The number of
finite order types is absorbed in the parameter factor; the numerical
table uses a bounded number of resource coordinates. Its correctness
depends on the specified size-first alphabet order and effective grade
indices. Arbitrary efficiently testable restrictions on actual letters
are not automatically covered.

Graph cores and decorated-graph algorithms are substantial antecedents,
too. Goldberg--Jerrum count decorating structures and sample graph
orbits through a core representation and automorphism-weighted
multiplicities \cite{GJ2000}. Their inspected report treats a
fixed-degree setting with unary degree profiles; it does not state
our canonical-prefix interface or the same uniform excess-parameter
bound. A sampler or total-count routine alone does not evaluate the
number of canonical representatives with a given prefix. That would
require lifting the prefix to the underlying representations and
counting the resulting constrained family. In this setting that
adaptation succeeds: splitting the invariant prefix lift into joint
weak types makes the automorphism weights cancel, leaving one numerical
fibre count per canonical type. The interval DP evaluates those counts
in parameter-uniform polynomial bit time. The appendix gives this
positive conversion, rather than treating the absence of a prefix
theorem in the older paper as a novelty barrier.

The undirected kernels also occur as polymer topologies. Haruna,
Horiyama and Shimokawa's catalogue has the same small unrestricted
connected multikernel counts, $3,15,111$, at cycle ranks $2,3,4$
\cite[Table~1]{HHS2017}. Azam--Shurbevski--Nagamochi provide
generation results for a tree-like graph family with loops, and obtain
a polymer subclass by a degree filter \cite[Theorem~3]{ASN2020}.
These are relevant structural and algorithmic comparisons. A connected
catalogue does not by itself index a disconnected class with arbitrary
tree and unicyclic components, and a delay bound before a filter does
not automatically survive it.

\paragraph{Weighted cyclic alphabets and reflection.}
Explicit-alphabet bracelet ranking is already given by Adamson, Gusev,
Potapov and Deligkas. The detailed CPM proof gives
$O(q^2\ell^4)$ operations for alphabet size $q$ and length $\ell$
\cite[p.~4:15, Lemma~29 and Theorem~30]{AGPD2021}.
The final paper has an inconsistent $q$ rather than $q^2$ in its early
Theorem~5 and conclusion; we use the conservative detailed-proof bound,
also stated in Adamson's thesis, Theorem~14 \cite{Adamson2021}.
The present results do not depend on choosing the smaller exponent.

The thesis separately treats necklaces whose multiplicity vector $P$
solves $AP=C$. Its count, rank and unrank operation bounds are
$O(q\ell C_*)$, $O(q\ell^2C_*)$ and
$O(q\log q\,\ell^3C_*)$, where $C_*=\prod_i C_i$
\cite[Section~7.2, Theorems~21--23]{Adamson2021}.
The budget table has $\prod_i(C_i+1)$ states when zero coordinates are
included. A fixed number of equations therefore does not make these
bounds polynomial in arbitrary binary budgets. Nevertheless, a positive
scalar size constraint with target $n$ has one budget and $\ell\le n$,
which is precisely the numerical-size regime relevant here. Weighted
necklace indexing on an explicit alphabet must be credited as prior art.

Tree letters create a further implementation issue: a grade can contain
exponentially many isomorphism types. Literally looping over all letters
would be too expensive. This does not make an explicit factor $q$ a
novelty barrier by itself. Comparisons with a threshold can often be
aggregated by ordinal intervals. Even the retained free letter in the
earlier enclosing-bracelet recurrence admits a polynomial aggregation
under its specified comparison dependencies. Our independent closure
proof uses finite automata, the classical Hadamard-product closure of
recognizable series \cite[Section~6]{Reutenauer1994}, and Burnside's
lemma. These are supporting constructions, not separate priority claims.

The subtlety is that the two orientations must test the same word.
For $a<b<c$, the necklaces $abc$ and $acb$ represent one bracelet.
At threshold $acb$, the second necklace passes a one-orientation test,
but their least bracelet representative $abc$ does not. Dividing a
necklace count by two also fails for reversal-fixed classes. The oracle
therefore couples the two directional tests and handles reflection
fixed points with their correct multiplicities. Its threshold may be
noncanonical or have the wrong total weight, because such words occur
during prefix search.

The graph interpretation also predates this work. Karim--Sawada--
Alamgir--Husnine explicitly generate unicyclic graphs as bracelets of
rooted trees \cite[Introduction]{KSAH2013}. Free-tree decomposition
through one centroid or two adjacent centroids is likewise classical
\cite{Wilf1981Free,Wilf1989Update}. Our complete background combines
these component indices into a multiset and stores that entire multiset
in one fixed slot. The degree capacities, permitted cycle lengths,
bipartiteness and reconstruction must all agree with the index order.
The parameter is
$\kappa(G)=\sum_C\max(|E(C)|-|V(C)|,0)$: arbitrary tree components
must not cancel positive core excess as they could in the net sum
$|E(G)|-|V(G)|$.

The same-contract derivation therefore narrows the contribution of the
indexing construction. Its general finite-slot mechanism and qualitative
parameter-uniform graph index are explicit adaptations and compositions
of established methods. The directed decomposition, restriction
translations, effective component oracles and their costs still require
the proofs supplied here. The most concrete quantitative content is the
complete cost ledger, especially the sparse bracelet calculation.
Proposition~\suppref{prop:shared-enclosing-compiler} can match those numerical
budgets for the specified older recurrence structure; correctness of its
anchored cells is a separate obligation.

The periodic-omission criterion in
Appendix~\suppref{par:enclosure-periodic-omission} has a classical numerical
core. Every border of a power of a Lyndon word is a power of that same
word; this observation appears explicitly in Kociumaka's full version
\cite[full version, proof of Lemma~3.9, p.~6]{Koc2016}. For a canonical word of length
$n$, primitive-root length $d$ and anchor length $t$, intersecting those
border lengths with $j<t$ and $j\le n-t$ gives $d<t\le n-d$.
The specific application here is the characterization of the explicitly
defined property-list language and its canonical image, rather than a
new general periodicity principle. Historical priority of that
application is not asserted. The finite-word comparison convention is
essential: the criterion alone does not exhibit an execution error of
the published bracelet recurrence. Neither this criterion nor the
classical residual-state obstruction gives improved oracle resource
bounds or a separation from all reorganized counting methods.

\subsection{Later citations answer different questions}

The checked 2025--2026 citing literature mainly develops the algebraic
motivation for functional digraphs. Bridoux--Crespelle--Phan--Richard
count solutions to division equations for sums of cycles, with a bound
polynomial when the divisor is fixed \cite[Theorem~1]{BCPR2026}.
Crespelle--Phan--Richard study factorization and polynomial equations
restricted to the cycle part \cite{cpr2025}; their HAL and SSRN
records are treated as versions of one work. Neither result determines
the transient trees of a functional graph. A loop and a loop with an
incoming leaf have the same periodic part, which already shows why
cycle-part equations cannot replace a full graph-generation theorem.

Gadouleau--Johnson study formal sums and injective partial
transformations, including division over $\mathbb F_2$
\cite{GJ2026}. Here two copies cancel, whereas two equal
components remain present in an ordinary graph multiset. Alekseyev's
composition-identity work counts labelled ordered pairs of endofunctions
and uses unlabelled types with automorphism weights
\cite{A2026}. Replacing its type generator improves that
part of the calculation, but does not remove the separate costs of
homomorphism counts, canonicalization, lookup or large-integer
arithmetic. These distinctions explain why the citing papers are
relevant applications without automatically settling Q1--Q4.

The resulting picture is more informative than a yes-or-no priority
verdict. Mapping-pattern CAT has an explicit old antecedent; linear
delay has a short derivation using older substring operations;
restricted generation has both old ingredients and directly solved
subclasses; and extensions beyond functions have an earlier monotone
large-space route. The present generation, compact-state,
mutable-array, equality-class and indexing results must each be
assessed against their full stated contract. Differences in output
representation, initialization and terminal gaps, memory, input
restrictions and parameter dependence are mathematical distinctions;
a missing citation or a renamed classical primitive is not evidence
of a new result.

\section{Generation at exact branching excess}
\label{sec:response-generation}

We use the branching excess and graph conventions of
Section~\ref{sec:compact-conventions}; opposite arcs are permitted.
A sink has outdegree zero, and an \emph{ordinary source} has indegree
zero and outdegree one. A degree pair lists indegree first and
outdegree second.
In this section, source-free means that no ordinary source remains;
branching vertices of indegree zero may still occur.
An ordinary source's pendant chain continues through vertices of degree pair
$(1,1)$, stopping before the first different attachment vertex.

We generate one representative of every isomorphism class at prescribed
size $n$ and exact excess $k$. A \emph{full-delay} bound includes the
time before the first output and after the last, as well as every gap
between outputs. Working space is measured in words sufficient for
vertex identifiers and normalized parameters. Degree caps are
nonnegative integers, normalized to at most $n$ or marked unbounded;
arbitrarily long input encodings additionally incur their reading cost.
The empty graph is handled separately: it has excess zero and is not
included when connectedness is required.

\begin{theorem}[Quadratic delay with linear working space]
\label{thm:response-quadratic}
For fixed $k\ge0$ and $n\ge1$, all unlabelled simple $n$-vertex digraphs
with $e_+=k$ can be generated with $O_k(n^2)$ full delay and $O_k(n)$
working words. Any combination of weak connectedness, loop exclusion,
and uniform upper bounds on indegree and outdegree is permitted.
\end{theorem}

The proof appears in Appendix~\suppref{sec:de4-quadratic} and its connected
and degree-capped continuations. For the possibly disconnected class, Section~\ref{sec:main-e4-contract-comparison}
also gives a short classical-method derivation of the quadratic
bound. A different construction improves the delay in that class.

\begin{theorem}[Near-linear delay at arbitrary directed height]
\label{thm:response-nearlinear}
For fixed $k\ge0$ and $n\ge1$, all unlabelled simple $n$-vertex digraphs
with $e_+=k$ can be generated with deterministic full delay
\[
 O_k\bigl(n\log^3(n+2)\bigr)
\]
and $O_k(n\log^2(n+2))$ working words. Loops may be forbidden, and
uniform upper bounds on both indegree and outdegree may be supplied.
This theorem concerns the possibly disconnected class. For $k=0$ its
background generator has linear full delay and linear working space.
\end{theorem}

The second theorem trades
linear workspace for a polylogarithmic factor; it does not improve the
connected guarantee. Both results require more than a canonical parent:
the exact-size search must avoid long stretches without output, and its
actual parent and child queries must meet the stated cost bounds.

The two constructions address this in different ways. The connected
construction contracts sequences of preferred extensions, so that a
smaller search state represents a graph of exactly the target size.
The faster, possibly disconnected construction instead completes each
positive-excess part with all backgrounds of the remaining size.
The common objective is to ensure that each visited search state yields
an output; the later cost analysis bounds the work needed to move
between these states.

\subsection{Comparison with direct adaptations of older algorithms}
\label{sec:main-e4-contract-comparison}

There is a simpler baseline for the same possibly disconnected class.
Retain all arcs leaving vertices of outdegree at least two. This
intrinsic seed has at most $2k$ arcs and $3k$ nonisolated vertices;
pad it with isolates to the target size. Within one seed stratum,
add an arc only at a vertex of outdegree zero. Every state already
has exactly $n$ vertices and excess $k$, and both degree caps survive
the inverse deletion. Hence exact excess does not force a size-filtered
vertex-reduction search.

The deletions commute, so Ramon--Nijssen's dense-augmentation framework
applies after its directed and root-group interfaces are checked
\cite[Theorems~1 and~5]{RN2009}. It gives the first row below, with
potentially exponential retained storage. Alternatively, choose the
first outdegree-one arc in a canonical labelled representative as
the parent deletion. A complete child query scans at most $n^2$
additions, each costing $O_k(n)$ for sparse canonization and the parent
test. Keeping only the least accepted complete code above the previous
child's code removes duplicate realizations without storing a child
catalogue. Classical reverse search and alternating output then give
the cubic, linear-space second row \cite{McKay1998,avis96,Uno2003}.
A stronger baseline uses the intrinsic split into positive-excess
components and a zero-excess background. On the positive part, delete
an ordinary source if possible; otherwise suppress a legal $(1,1)$
vertex. Select the first eligible vertex in a canonical representative.
A terminal core with no ordinary source has at most $3k$ exceptional vertices and
$4k$ connecting paths, each with at most one ordinary internal vertex,
so at most $7k$ vertices. The inverse list needs only source attachments
and arc subdivisions: at most $2n+k$ trials. Testing each separately
gives $O_k(n^2)$ child queries. At each positive-core event, emit all
backgrounds of the remaining size; isolated sinks witness that every
such fibre is nonempty. The capped background iterator's full-gap
guarantee is a stated dependency, not inferred from a CAT bound.
This proves the third row below without preferred rays or dynamic
batches (Proposition~\suppref{prop:e4-quadratic-classical-baseline}).

These are deductions from established methods, not exact graph theorems
quoted from those sources. The complete proofs, including all boundary
gaps, are Propositions~\suppref{prop:e4-rn-exact-seeds},
\suppref{prop:e4-cubic-seed-baseline}, and~\suppref{prop:e4-quadratic-classical-baseline}.

\begin{center}
\small
\begin{tabular}{@{}P{.28\textwidth}P{.24\textwidth}P{.23\textwidth}P{.16\textwidth}@{}}
\toprule
Construction & Full delay & Working storage & Connected option\\
\midrule
Dense augmentation on seeds & $F(k)(n+1)^5$ operations$^\dagger$ &
potentially exponential & not proved\\[1ex]
Canonical seed traversal & $O_k(n^3)$ & $O_k(n)$ words & not proved\\[1ex]
Two-rule positive core plus background & $O_k(n^2)$ & $O_k(n)$ words & not proved\\[1ex]
Theorem~\ref{thm:response-quadratic} & $O_k(n^2)$ & $O_k(n)$ words & yes\\[1ex]
Theorem~\ref{thm:response-nearlinear} &
$O_k(n\Lambda(n))$ &
$O_k(n\log^2(n+2))$ words & no\\
\bottomrule
\end{tabular}
\end{center}
Here $F(k)=2^{O(k\log(k+1))}$ and
$\Lambda(n)=\log^3(n+2)$.
All rows permit the same loop convention
and both degree caps, include whole-graph output and finite root work,
and prescribe no particular listing order. The last four rows use
the ordinary-word model of this paper. $^\dagger$The first uses the
source's elementary-operation model for a potentially exponential
table; its pointers need not fit an ordinary word. Appendix~\suppref{sec:e4-rn-seed-baseline}
states this model distinction explicitly. It is the second row that
provides a direct comparison in the same small-space model;
the third row strengthens it to the quadratic bound.

For example, the seed $v\to a,v\to b$ has excess one. After padding
with a fourth vertex $c$, each of $a,b,c$ may have no outgoing arc or
one outgoing arc; none can become a new branch vertex. Thus every
state has the requested size and excess, before any canonical test.
The disconnected quadratic guarantee is therefore a short
classical-method synthesis. The residual E4 comparisons are the
nearly linear delay--space tradeoff and the connected quadratic
construction. Different freely chosen listing orders are not
an independent novelty distinction.

\subsection{Reduction rules and finite roots}
\label{sec:main-reduction-rules}

The loop-permitting reduction system has five operations:
\begin{enumerate}
\item delete an isolated sink;
\item delete an isolated one-vertex loop component;
\item delete an ordinary source;
\item delete an indegree-one sink whose predecessor has outdegree one;
\item suppress a non-loop $(1,1)$ vertex $p\to v\to w$, replacing its
two incident arcs by $p\to w$, only when that shortcut is absent.
The case $p=w$ is allowed.
\end{enumerate}
Each operation preserves branching excess. A graph is \emph{irreducible}
when none applies. To obtain a parent function, first choose a canonical
labelled representative. Give isolated-sink deletion first priority;
next delete an ordinary source on a longest pendant chain, breaking ties
in that representative; then use the remaining applicable rules in a
fixed order. Only the resulting parent isomorphism class matters.
For connected generation terminal small graphs are treated separately.
With degree caps the connected construction changes the later priorities
and the preferred extension, as specified in its companion proof; the
source-chain example below does not define every such variant.

For $k>0$, irreducible roots have at most $4k$ vertices. The loopless
system forbids suppressions that create a loop and handles isolated
directed two-cycles separately; its root bound is $5k$. The finite roots
can therefore be searched within a parameter-only cost, including failed
root trials and transitions, without storing previously generated
outputs. Zero-excess terminal exceptions are handled directly. This
cost is included in $O_k$ and need not be practical for growing $k$.

The finite roots also have a useful structural refinement.
For exactly the five loop-permitting reductions just stated,
Appendix~\suppref{sec:four-k-equality} classifies every irreducible
graph attaining the bound $4k$: it is obtained from a $k$-vertex
functional digraph of indegree at most two by attaching fixed
three-vertex gadgets to its indegree deficits. This is a reduction-specific
equality theorem. Binary-mapping enumeration and the related degree
arithmetic in phylogenetic kernels are classical; the appendix explains
the comparison, including cyclic generators. The classification does
not improve the delay or parameter factor for all remaining roots.
For loop exclusion the reduction system is modified and uses a $5k$
root bound; the $4k$ equality classification is not asserted for that
different system.

\subsection{One family: from withheld outputs to output states}

In the connected construction, a \emph{preferred extension} $E$ is chosen
to add one vertex while satisfying $P(E(H))\cong H$ and preserving the
target class. Its iterates form disjoint extension rays. A \emph{base}
is a graph $B$ with no parent or with $E(P(B))\not\cong B$; repeatedly
undoing preferred extensions gives the unique base $\operatorname{Base}(H)$.
The projected parent of a base is $\operatorname{Base}(P(B))$ when
defined. A base of size at most $n$ then represents the size-$n$ output
$E^{n-|V(B)|}(B)$. Establishing such an extension under all degree caps
requires the separate construction in the companion. The following
family illustrates the ordinary-source case.

Let $J(L,S)$, $L\ge S\ge1$, have vertices $b,b',r,r'$ and arcs
\[
 b\to b',\quad b'\to b,\quad b\to r,\quad
 r\to r',\quad r'\to r,
\]
with two disjoint incoming paths of lengths $L,S$ attached to $r$.
Length counts new vertices. This loopless connected graph has
$4+L+S$ vertices, excess one, indegree at most four and outdegree at
most two. Its two pendant paths are its ordinary source chains.

In the reduction forest, the parent $P$ deletes the tip of a longest
source chain; the preferred extension $E$ prepends a vertex to one.
Thus $P(J(L,S))\cong J(L-1,S)$ when $L>S$ and
$E(J(L,S))\cong J(L+1,S)$. Equal paths are interchangeable by an
automorphism. Put $B_s=J(s,s)$. For $s\ge2$,
\[
 P(B_s)\cong E(B_{s-1}),\qquad
 E(P(B_s))\not\cong B_s.
\]
Consequently the bases $B_s$ form a path in the search obtained by
contracting preferred-extension rays. At target size $n\ge4+2s$, its state
$B_s$ represents the actual connected output
\[
 \Phi_n(B_s)=E^{\,n-4-2s}(B_s)\cong J(n-4-s,s).
\]

The difference matters quantitatively. In the ordinary forest, the path
between $J(n-5,1)$ and $J(n-6,2)$ has $2n-14$ edges for $n\ge8$;
all its internal vertices have fewer than $n$ graph vertices. This is
not a claim that these outputs are consecutive in the full enumeration.
It shows why a correct reduction tree, filtered for size $n$, supplies
no immediate bound on unreported work. In the projected forest every
visited base already represents a size-$n$ output. The long extension
is materialized directly rather than by repeatedly canonizing each
intermediate graph.

Use Uno's alternating-output method~\cite[Section~2]{Uno2003}: output
even-depth nodes on entry and odd-depth nodes on exit. Between outputs, at most
two parent and two child queries are required, including initialization
and exhaustion within one tree
(Lemma~\suppref{lem:e4-alternating-all-output}). Only the current node,
a departing-child key and a parity bit are retained. Finite-root
transitions have parameter-only cost. The projected child analysis
must include exits late along a contracted ray; the corresponding
lemmas in Appendix~\suppref{sec:de4-capped-rays} give $O(n+k)$ trials per
query, each with $O_k(n)$ construction and parent-test cost. This
establishes the quadratic bound, rather than merely a correctness
argument for contraction.

\subsection{Positive components and nonempty background fibres}

For the faster, possibly disconnected algorithm, split each graph
intrinsically as
\[
 G=H\mathbin{\dot\cup}B,
\]
where $H$ contains its positive-excess weak components and $B$ its
zero-excess components. A component has zero excess exactly when every
vertex has outdegree at most one. Hence $B$ is a partial functional
digraph. Here the positive-component core $H$ is the whole positive
part, not the suppressed multikernel used for indexing. The split is
preserved by every isomorphism.

Traverse all positive-component cores $H$ of excess $k$ with $|V(H)|\le n$.
At the designated output event for $H$, emit its entire \emph{fibre}
of backgrounds of size $n-|V(H)|$. Every fibre is nonempty: that many
isolated sinks always form a permitted background, including with both
degree caps and loop exclusion. Different cores and backgrounds give
different graph classes by the intrinsic split.

The same family makes the change of output object concrete. At size
twelve, the connected ray construction and the fibre construction use
the following data:
\[
\begin{array}{c|c|c}
 \text{positive core}&\text{connected ray output}&\text{background size}\\\hline
 B_1=J(1,1)&J(7,1)&6\\
 B_2=J(2,2)&J(6,2)&4\\
 B_3=J(3,3)&J(5,3)&2\\
 B_4=J(4,4)&J(4,4)&0.
\end{array}
\]
The last column specifies a whole fibre, not just isolated padding.
For $B_3$, admissible two-vertex backgrounds include two isolated sinks,
one directed edge and a directed two-cycle. The faster algorithm visits
all positive cores, not only the displayed ray bases; the two
constructions use different search objects and need not have the same
output order.

\subsection{Why the positive-core queries are fast}

Fix a current positive part $H$, called the \emph{host}. A child query
must test many local modifications of $H$ and identify their canonical
parents. Rebuilding a complete canonical code for every trial would
give the quadratic bound. The faster construction preprocesses the
host once and represents each trial by a short description of its
changes. The argument below explains why these descriptions stay short
even when the host contains long directed chains.

Choose one outgoing arc at each nonsink of $H$, obtaining a partial
functional \emph{spine}. Exactly $k$ extra arcs remain. Order these
arcs and give their $2k$ endpoint occurrences distinct marks. Every
weak component of the spine contains a mark: otherwise no extra arc
would meet it, making it an entire zero-excess component of $H$.
There are therefore at most $2k$ spine components.

For a cyclic spine component, its least mark selects the unique cycle
root whose attached tree contains that mark. This anchors the directed
cycle word. Ordinary source leaves are unmarked, so inserting or
deleting one changes neither the anchor nor the component order.
Minimizing the resulting complete code over at most $2^k k!$ marked
spine choices gives a canonical graph. Equal minimizing choices give
the same labelled decode, so their physical selected leaves lead to
isomorphic parents. The marks are an internal device; they add no
structure to the output graph.

The expensive part is updating its attached trees for many candidate
leaves. For a coloured rooted tree, use the code
\[
 c(v)=\textnormal{(}\,\operatorname{col}(v)
          c(c_1)\cdots c(c_d)\,\textnormal{)},
\]
ordering children by subtree size and then by their actual code.
Sizes are sorting metadata, not symbols repeated inside the code.
Choose the last largest child as heavy; it is also last in the child
list. Fix the original host and a constant combined edit budget $C$,
chosen to bound the total perturbation of two child sizes. At a vertex
with at least two children, let $h_1,h_2$ be the largest and
second-largest host child sizes. A heavy arrival
can change the sorted position only when $h_1-h_2\le C$. Light arrivals
at least double the subtree size; such nearly balanced heavy arrivals
increase it by a fixed factor outside $O(C)$ small cases. There are
therefore $O_C(\log n)$ critical ancestors per attachment path. Their
host-based jump links are static and serve both batches of edits.
Between them, an unchanged prefix and suffix surround the changed
subtree. Thus even a very long unbalanced chain requires only
$O(\log n)$ host-text pieces per variant.

The host preprocessing uses the older persistent-string structure of
Alstrup--Brodal--Rauhe \cite[Section~4, Lemma~5; Appendices~B--C]{ABR1998};
the proceedings version states the same slower comparison interface
\cite[Lemma~4.1]{ABR2000}. Put $L=\log(s+2)$ for an $s$-vertex host.
There are $O(sL)$ child-sort comparisons and $O(s)$ string constructions.
With unit-cost signature access these take $O(sL^2)$ operations.
Replacing signature access by deterministic balanced dictionaries costs
another $O(L)$ factor in time, while retaining every temporary signature
and string costs $O(sL^2)$ words. Host preprocessing therefore takes
$O(sL^3)$ time and $O(sL^2)$ space. Each variant adds $O(L^3)$ time;
the detailed proof is Proposition~\suppref{prop:e4-abr-rooted-batch}.
The companion includes the more conservative Mehlhorn--Sundar--Uhrig
implementation as an independent baseline \cite{MSU1997}.
Dynamic strings and their tree-isomorphism applications also include
Gawrychowski et al.~\cite{GKKLS2016}; their high-probability update bound
is not being substituted for a deterministic one here.
Static longest common extension (LCE) queries then compare the piece
lists. The rooted batch lemma
(Appendix~\suppref{sec:e4-heavy-rooted-batch}) also maintains the longest
ordinary source chain and its first physical leaf. This annotation is used by the present full-parent-code implementation: a candidate's canonical parent can delete an old leaf,
not necessarily the inserted one. The algorithm first builds the leaf
candidates, finds their actual selected deletions, and then performs
an adaptive second batch to test their full parent codes. A common
substring-comparison structure covers different host trees and spines;
local type numbers alone would not suffice.

These batches are complete. If a child has an ordinary source, transport
its selected deletion through the parent isomorphism: its class is an
ordinary leaf attachment to the host. A source-free child cannot reduce
to a source-bearing host under the remaining rules. For a source-free
positive core, at most $3k$ vertices have degree pair different from
$(1,1)$. Maximal ordinary paths between them give at most $4k-s$
directed sides, where $s$ counts sinks. Subdividing any arc on one side
gives the same isomorphism class, even when its arcs are not related
by host automorphisms. Together with $s$ sink extensions, at most
$4k$ further trials suffice. Their complete canonizations can be
charged individually. Appendix~\suppref{sec:e4-positive-component-batch}
proves the resulting near-linear parent and child query bounds.

An old-leaf example clarifies the scope of that implementation.
Take $H$ with arcs $0\to4$, $1\to2,1\to3,1\to4$ and the cycle
$2\to3\to4\to2$. Under the explicit code convention,
$H+(5\to2)$ selects old leaf $0$, whose deletion still gives $H$
up to isomorphism. But $H+(5\to3)$ is the same child class and
selects new leaf $5$. In general, transporting a canonical deletion
through a parent isomorphism yields a realization in which the new
leaf belongs to the selected deletion orbit. Thus an orbit-aware
insertion test can be complete; equality with a single physical
handle is a different test: in $H+(5\to4)$ the leaves $0$ and $5$
are twins, exchanged by an automorphism. An implementation may return
physical handle $0$ although the inserted leaf $5$ is in the same
selected orbit. Rejecting that labelled trial on handle inequality
does not implement an orbit test.
The second batch implements full parent-code equality here, without
a claim of universal necessity. Appendix~\suppref{sec:old-leaf-orbits}
gives the isomorphism and the general transport argument. It also
implements the orbit test with a secondary vertex mark while keeping
the original cycle anchors fixed. Letting the secondary mark select
an anchor could change the cycle cut or component order, invalidating
the unchanged-anchor argument. That alternative has the same
asymptotic bounds; it still requires an adaptive marked batch.

\paragraph{What the dynamic-string comparison establishes.}
Persistent lexicographic string comparison also predates this work:
Alstrup--Brodal--Rauhe provide it explicitly~\cite[Theorem~2.2]{ABR2000}.
Their displayed update bound assumes constant-time signature-dictionary
lookup. The specialization above explicitly pays for deterministic
balanced dictionaries, uses only their slower semantic comparison,
and discards the entire workspace between host queries.
The resulting improvement comes from applying an older backend more
carefully, not from inventing a persistent-string operation.
Nor is the adaptive second edit a new general data-structure operation:
given a structure that supplies the actual canonical leaf and the
required comparable codes, insertion followed by its selected deletion
is a constant-length update sequence. Our proof establishes these
graph-specific interfaces, including physical-leaf tracking, common
comparison across spines, and the space occupied by all temporary
versions. The longest-chain annotation implements the parent chosen
here; it is not a claim that every near-linear generator must use
that particular selector.

\paragraph{A second old backend reaches the same bound.}
Nishimoto, I, Inenaga, Bannai and Takeda already provide deterministic
LCE and substring-copy updates on one compressed text
\cite[Theorems~1--2]{Nishimoto2016}.
Append the completed subtree codes to a single catalogue in postorder.
Each parent copies its already completed child blocks in their sorted
order. The catalogue has logical length $O(s^2)$ but only $O(s)$
literal/copy phrases. Its compressed representation therefore gives
$O(s\log^2(s+2)\log^*(s+2))$ host-preparation time and
$O(s\log(s+2)\log^*(s+2))$ words. Only the root's length-$3s$ code
is materialized; original child occurrences retain physical vertex
identities. Proposition~\suppref{prop:e4-compressed-catalogue} supplies the
construction and model details. Combined with the unchanged
critical-ancestor variants, it reaches the same full graph bounds.

Thus neither availability of an old deterministic text structure nor
the particular ABR substitution is a novelty distinction. The remaining
candidate is the complete graph application and its proved query
interfaces. Nor is amortization alone a reason to reject an older
structure: a deterministic aggregate bound for every fresh batch of
$O_k(n)$ operations, with construction and disposal charged, bounds
one whole graph query in the worst case. Expected time and probabilistic
comparison errors are separate issues. The comparison does not establish
historical priority for the graph theorem.

\subsection{Completing the delay and space accounting}

A partial functional background splits into a sink-rooted forest and
a cyclic functional part. The degree-capped forest iterator uses the
intrinsic tree order given by size, root arity and child word. Its key
completion test is elementary. In an alphabet admitting a path at every
positive size, $p\ge1$ trees, each at least an admissible tree of size
$s$, can have total size $R$ exactly when $ps\le R$; for $p=0$,
feasibility is exactly $R=0$.
Use $p-1$ copies of the lower tree and one larger path when necessary.
Together with constant-time jumps between nonempty size--arity classes,
this gives an explicit, copyable linear-full-delay iterator. At a cycle
root, one incoming cycle arc consumes one unit of its indegree cap.
Fixed-content necklace generation supplies the cyclic order, and
copyable component catalogues supply their multisets. Caps zero and
one and the loopless forbidden cyclic size one are handled directly.
Appendix~\suppref{sec:e4-capped-background} gives these interfaces in full;
an amortized tree-generation bound alone would not justify them.

Within a fibre, background generation and writing the full graph cost
$O(n)$ per output. Between fibres, exhaust one background iterator,
perform the constant number of positive-core queries from the
alternating traversal, and initialize the next iterator. Every fibre
is nonempty, so no unreported sequence of cores intervenes. The same
accounting covers the first and last outputs and finite-root changes.
Finish a whole fibre before resuming the core traversal; ancestor
fibres need no saved state. The background adds only $O(n)$ words to
the core-query workspace. This proves
Theorem~\ref{thm:response-nearlinear}; the precise composition is in
Appendix~\suppref{sec:e4-functional-fibres}.

Canonical construction and reverse search are established
methods~\cite{McKay1998,avis96}. The content here is the stated
combination of exact-size outputs, complete inverse trials, actual
canonical parent selection and compatible delay and space bounds;
historical priority for that full combination is not asserted.
The finite checks exercise its component identities and small graph
decompositions, not a benchmarked optimized implementation of the
whole generator.

There is also a linear-space tradeoff: if every simple directed path
has at most $h$ edges, Theorem~\suppref{thm:e4-path-bounded} gives
$O_k(n(h+1)\log(n+2))$ full delay and $O_k(n(h+1))$ working words,
with both degree caps and optional loop exclusion. This separate
result is useful for fixed $h$; it is not needed by the height-independent
fibre argument.

\section{Counting and indexing by bounded cores}
\label{sec:response-indexing}

Generation visits every isomorphism class, whereas an index supports
direct access to a specified class. Here \emph{count} returns the number
of classes, \emph{rank} maps an input graph to its zero-based position,
and \emph{unrank} reconstructs a graph from that position. The order is
part of the specification. The central requirement is a bound
$F(k)(n+2)^c$ with an absolute exponent $c$, rather than
$n^{O(k)}$. All indexing bounds below count bit operations and include
the construction of the required numerical tables.

\subsection{The graph classes and their orders}
\label{sec:main-index-classes}

For a digraph, recall the branching excess
$e_+(G)=\sum_v\max(d^+(v)-1,0)$. For an undirected graph define instead
\[
 \kappa(G)=\sum_{C\in\operatorname{Comp}(G)}
             \max\bigl(|E(C)|-|V(C)|,0\bigr).
\]
Trees and unicyclic components contribute zero to $\kappa$.
This parameter cannot be replaced by net excess $m-n$: adding isolated
vertices can cancel arbitrarily large positive excess without simplifying
the nontrivial components. If there are $t$ tree components, then
$m-n=\kappa(G)-t$.

Both indices represent a graph by a small \emph{multikernel} and its
\emph{decorations}. The multikernel retains the branching structure;
it may have loops and parallel arcs or edges. The decorations recover
the trees and paths removed during its construction, together with
the components outside the positive-excess part. The precise directed
and undirected decompositions are given below.
A \emph{slot} is one position in the decoration vector: a kernel
vertex, a kernel arc or edge, or the single background position. Its
\emph{type} specifies which objects can occupy it, such as a rooted
tree with a particular root capacity or a path word. A typed action
preserves these alphabets. A signed action may also reverse a path word
when it transports an edge. Canonicalization minimizes the complete
decoration vector over this one finite action; it never minimizes
its coordinates independently.

Fix a canonical kernel catalogue and its slot order once; the remaining
order choices are specified by the decoration indices below.
Concretely, choose a canonically labelled representative of each finite
multikernel and an effective order of these representatives and their
individual vertex and edge or arc positions. Order each decoration
alphabet by weight and its prescribed within-grade index; a \emph{grade}
is the set of letters of one weight. Minimize the
whole decoration vector under the kernel action and compare the resulting
vectors lexicographically. Joint weak types below partition the counting
problem; they are not extra outer keys in this final ranking order.

\Needspace{13\baselineskip}
\begin{theorem}[Directed graph indexing]
\label{thm:response-indexing}
For prescribed $n,k\ge0$, simple digraphs on $n$ vertices with
$e_+=k$, allowing loops and sinks, admit count, rank and unrank in
$2^{O(k\log(k+1))}\operatorname{poly}(n+2)$ bit time and space, with
polynomial exponents independent of $k$ and of input degree caps.
Weak connectedness, loop exclusion, maximum indegree and outdegree,
an exact arc count, an exact number of
weak components and a prescribed outdegree multiset may be imposed
as in Appendix~\suppref{sec:forward-core-refinements} and
Corollary~\suppref{cor:outdegree-profile}. These restrictions may be combined.
The order is canonical multikernel first, followed by the lexicographic
order of its canonical typed decoration vector, including the entire
background as a fixed final slot.
\end{theorem}

\begin{theorem}[Undirected graph indexing]
\label{thm:response-full-undirected}
For prescribed $n,k\ge0$, simple undirected graphs on $n$ vertices
with $\kappa=k$ admit the same form of parameterized bit bound.
An input maximum degree and bipartiteness may be imposed separately
or together; the polynomial exponents are also independent of the
degree bound. The order is canonical positive-excess multikernel first,
followed by its canonical signed decoration vector, with the background
as a fixed final slot. In the bipartite version, an edge-parity-pattern
orbit is inserted between the kernel and the decoration vector.
\end{theorem}

The complete statements and constructions are
Theorem~\suppref{thm:slot-index} with its graph specialization and
Theorem~\suppref{thm:undirected-background-index}. The alphabets and their
within-grade orders are prescribed by those constructions. In the signed
case the order uses involution-orbit tokens and orientation bits, as
specified in Theorem~\suppref{thm:signed-index}. Neither theorem promises
adjacency-matrix lexicographic order or the original functional-digraph
generator's order. Empty classes have count zero and no valid ranks.
At $n=k=0$ the unrestricted class contains the empty graph; imposed
restrictions are still checked, and the connected class is empty.

For the directed construction, take all vertices reachable from a vertex
of outdegree at least two. In the induced graph on this forward closure,
suppress vertices having indegree and outdegree one. Degrees for this
suppression are measured inside the closure, not in the whole graph.
The resulting intrinsic multikernel has at most $3k$ vertices and $4k$
arcs. Its vertices carry rooted trees, and its arcs carry words of rooted
trees describing the suppressed paths. Whole weak components of the
original graph disjoint from the closure form a partial-functional
background; other outside vertices belong to the attached trees.
This intrinsic kernel differs from
the terminal object of the generation algorithm's reduction tree.

In the undirected case, first separate the components of positive
excess. Delete their pendant trees and suppress degree-two paths. The
remaining multikernel has at most $2k$ vertices and $3k$ edges.
Its vertex decorations are rooted trees; its edge decorations are
words that may be reversed by a kernel automorphism. The remaining
tree and unicyclic components form the background. Loops and parallel
edges are permitted in both multikernels even though the expanded
graphs are simple. Their admissible decorations enforce simplicity.
The structural bounds and reconstruction bijections are proved in
Appendix~\suppref{sec:forward-core-indexing} and
Lemma~\suppref{lem:undirected-kernel}.

The weight convention makes the size budget unambiguous. A vertex-tree
decoration includes its kernel root. Each edge-word letter counts the
inserted path vertex and its attached rooted tree; an empty word has
weight zero. The background counts all its vertices. The decoration
weights therefore sum to $n$, without adding the kernel order again.

Simplicity has concrete local tests. In a directed parallel-arc bundle,
at most one word may be empty; different nonempty paths use distinct
new vertices. Excluding directed loops forbids an empty word on a loop
slot. An undirected nonloop parallel bundle has the same at-most-one-empty
rule, while an undirected loop needs at least two internal tree letters,
so its expanded cycle has length at least three. For bipartiteness an
edge pattern records the parity of its expanded path length. It is
admissible exactly when colours $c(v)\in\{0,1\}$ can be assigned to
kernel vertices so that a path from $u$ to $v$ has length congruent to
$c(u)+c(v)$ modulo two. A loop must have even path length.
The group acts on these patterns; complementing colours does not create
an additional graph or a factor of two.

\paragraph{A graph behind the tuple.}
Take the directed multikernel consisting of one vertex $p$ and two
loop slots. Give $p$ its singleton tree, one loop the empty word, and
the other a one-letter singleton-tree word. Expansion gives vertices
$p,x$ and arcs $p\to p$, $p\to x$, $x\to p$: size two and branching
excess one. The weights are $1+0+1=2$. Interchanging the loop slots is
a kernel automorphism, so the two assignments represent one graph.
Making both words empty would violate simplicity. This example shows
why both the full slot action and the decoration restrictions belong
to the index, even when the input graph itself has no parallel arcs.

\subsection{Why many large alphabets do not increase the polynomial degree}
\label{sec:main-index-alphabets}

There are at most $7k+1$ directed decoration slots or $5k+1$
undirected slots, including the background. A slot alphabet can contain
exponentially many trees or words of a given weight, so listing its
letters is unsuitable. A direct dynamic programme ranging independently
over one weight budget per slot would have $n^{O(k)}$ states.

The finite-slot interface instead assumes a graded alphabet
$\mathcal A_t=\bigsqcup_{w\ge0}\mathcal A_{t,w}$ for each type $t$.
Every finite grade has an index, and letters are ordered first by weight
and then by their grade rank. The supplied operations count a grade,
recover the weight and grade rank of an actual letter, and decode a grade
rank. Their bit time, workspace, preprocessing and encoding costs are
charged. Uniformity is essential: if a degree cap is an input, these
operations must have polynomial exponents independent of that cap.
Grade-count bit lengths and letter encodings must also satisfy the
uniform polynomial bounds of the interface. This is stronger than
a separate polynomial-time algorithm for every fixed cap.
Numerical trial letters are ordinal tokens;
only selected output letters are decoded. An ordinal token records
a letter's weight and numerical position within its grade, without
constructing the tree or word that the letter represents.

Let $\Gamma$ be the finite group acting simultaneously on the slots.
In the graph applications this is the full multikernel automorphism
action, including permutations of individual parallel arc or edge
slots; it preserves the slot types. In the undirected case it also
records the incidence-compatible orientation reversals.
For each letter type, record which slots have equal letters and the
relative order of those equality blocks. Together these records form a
\emph{joint weak order type}. Canonicalize the whole type under the
same element of $\Gamma$, rather than sorting each letter type
independently. There are at most $q^q$ types for $q$ slots. Once a
canonical type is fixed, its stabilizer fixes the increasing letter
values assigned to its blocks; no further division by the group order
is needed.

For example, within one slot type, the tuples $(a,b,a)$ and $(c,d,c)$ have the same weak
order type whenever $a<b$ and $c<d$: the first and third slots agree,
and the second is larger. The type records this pattern; the numerical
fibre supplies the actual ordered pair of letters. The group action
must still be applied to the complete tuple before choosing the
canonical type.

The remaining numerical problem selects increasing letters in ordinal
intervals with a prescribed total weight. Intersect those intervals with
grade boundaries. For example, if a segment contains $b$ letters of
one weight and three successive blocks select distinct letters there,
it contributes $\binom{b}{3}$ choices, without inspecting a single
letter. A dynamic programme processes these segments and tracks one
total weight. Sequential convolutions combine the types. The number
of types contributes to $F(k)$, rather than becoming an exponent of $n$.

To count canonical tuples with a given prefix, restrict the corresponding
block intervals and apply the same calculation. Counts of preceding
prefix blocks give rank; monotone prefix counts permit binary-search
unranking. This is the classical completion-count principle
\cite{cover73,Kagey2024}. The substantive interface is the
\emph{canonical prefix count}, not merely the total orbit count or a
random sampler. The proof uses the classical homomorphism/splitting
method for group actions~\cite{glm97,gruner99};
Lemmas~\suppref{lem:types}--\suppref{lem:prefix} supply the weighted numerical
fibres and their costs.

The permitted finite-slot restrictions are retained joint weak types
and ordinal intervals for their ordered blocks. Arbitrary efficiently
testable predicates on actual letters are not included. Graph simplicity,
degree caps and the stated resource counts are realized by the explicit
restricted alphabets and type conditions in the cited appendices.
Fixed slot tuples allow zero-weight letters, including empty path words
and the empty background. The words and component multisets used to
build an alphabet have positive-weight constituent letters, so their
recursive definitions remain finite.

\subsection{Reversal, bracelets and the complete background}
\label{sec:response-background-extension}

The undirected action also reverses edge words. Its signed finite-slot
interface therefore requires indices for letters fixed by reversal and
for the two-element reversal orbits, together with their orientations.
An involution is a weight-preserving map $\iota$ with $\iota^2$ equal
to the identity. Each pair $\{a,\iota(a)\}$ of distinct letters is one
orbit token, with one bit distinguishing its two orientations. These
tokens and the fixed letters have the prescribed size-first grade order
used in the signed vector comparison.
An inexpensive reversal operation alone does not supply these counts.
Lemma~\suppref{lem:reversal-oracle} constructs the necessary word oracles.
Nonloop edge reversals are determined by the endpoint action; only
kernel loops have independent orientation flips. This incidence-compatible
action prevents an erroneous division by an arbitrary power of two.

The background needs three further constructions. A free tree is
indexed through its unique centroid or its pair of adjacent centroids,
using a multiset of rooted branches or an unordered pair of equal-size
halves. This classical decomposition avoids counting different choices
of a root~\cite{Wilf1981Free,Wilf1989Update}. A unicyclic component is a
cycle of rooted trees, modulo both rotations and reversal: a
\emph{bracelet}; this representation already underlies earlier
unicyclic-graph generation~\cite{KSAH2013}.
Finally, tree and unicyclic components form a multiset
of component letters. The whole multiset is one background letter in
one fixed slot, irrespective of its number of components.

For a degree cap $\Delta\ge2$, a rooted tree at a cycle vertex has root
capacity $\Delta-2$ and other-vertex child capacity $\Delta-1$.
Cycle length at least three enforces simplicity; even length enforces
bipartiteness. The centroid-tree capacities are different and are
handled in Lemma~\suppref{lem:free-tree-index}. Together with
Corollary~\suppref{cor:unicyclic-component-oracle} and
Lemma~\suppref{lem:mset-index}, these constructions include all small degree
caps and the case $k=0$. The empty background has count one at weight
zero; there are no empty component letters or empty bracelets.

\paragraph{A small threshold example.}
Let $a<b<c$ have weights $1,1,2$. At length three and total weight four,
the least bracelet representatives are $aac$, $abc$ and $bbc$.
There are two representatives at least $abc$, but only one at least
$acb$: $abc$ and $acb$ are rotations of opposite orientations of the
same bracelet. The wrong-weight threshold $abb$ again has two
representatives above it. Thus a prefix-count oracle must accept an
arbitrary threshold word, including noncanonical words and words whose
weight differs from the target. A one-orientation necklace test does
not suffice, and division of necklace counts by two mishandles
reflection-symmetric objects.

The basic closure statement is as follows. Suppose that positive-weight
letters have finite grades, ordered first by weight and then by a grade
index. Assume uniform polynomial-bit algorithms for counting a grade,
ranking an actual letter and decoding a grade rank, including
preprocessing and the lengths of all ordinal encodings. Then bracelets
of total weight $n$ admit polynomial-bit count, rank and unrank without
enumerating their letters. The order first compares word length and
then the least lexicographic representative under rotations and reversal.
The same algorithm counts representatives below any threshold word of
the prescribed length, including noncanonical and wrong-weight
thresholds. Any specified subset of $\{1,\ldots,n\}$ can be retained
as the allowed lengths, with its input-reading cost charged separately.
Uniform exponents in a supplied alphabet parameter are preserved.
This is Theorem~\suppref{thm:weighted-bracelet-closure}; it is the precise
interface needed by the unicyclic background.

Here is why the implicit alphabet is manageable. Cut its ordinal range
at the $n$ possible weight boundaries and at each of the $\ell$
threshold letters and their successors. There are at most $n+2\ell$
nonempty intervals. Within an interval, all comparisons with threshold
letters and the weight agree. The algorithm therefore uses one
transition pattern and the interval's binary-encoded cardinality,
rather than visiting its individual letters.

An $\ell$-state threshold test records suffix matches to the threshold
and rejects cyclic windows that are too small. If $D_a$ is the transition
matrix for a letter $a$, a closed-path identity makes
$\operatorname{tr}(D_{u_1}\cdots D_{u_d})$ the zero--one indicator for
acceptance of the periodic word $u^\infty$. Testing both orientations
of the \emph{same} word then uses
\[
 A(z)=\sum_a z^{\mathrm{wt}(a)}(D_a\otimes D_a^{\mathsf T}),
\]
where $\otimes$ is the Kronecker product. The transpose reverses the
order in the second trace. The sum couples the same actual letter in
both factors; a product of independent letter sums would count
different words. Interval aggregation applies to this coupled sum.

Finally, Burnside's lemma averages the fixed-word counts for rotations
and reflections. Rotation fixed words are repetitions of shorter words;
reflection fixed words have paired positions, with zero, one or two
fixed positions. A pair chooses one letter $a$ and contributes weight
$2\mathrm{wt}(a)$, so an interval of cardinality $b$ contributes $b$,
not $b^2$. This handles reflection symmetry instead
of dividing necklace counts by two. The companion proves the
closed-path identity, treats periods and the small nonfaithful actions,
and derives sparse renewal recurrences for the sharper cost table
below (Appendix~\suppref{sec:weighted-bracelet-oracle}). The underlying
trace and renewal identities are classical~\cite{FS2009}.
The reset-block decomposition already appears in necklace ranking
\cite[Section~4]{KRR2016}; finite matrix formulas for periodic points
and the odd/even reflection cases also predate bracelet ranking
\cite[Theorems~2.2 and~3.2]{KimLeePark2003}. These facts provide
structural precedents, without supplying the present implicit-alphabet
resource bounds by themselves.

\subsection{Explicit costs and the contribution of the composition}

Write $x=n+2$ and $F(k)=2^{O(k\log(k+1))}$, with a constant convention
at $k=0$. The constructions above give the following conservative
upper bounds. Input reading is charged in addition to each applicable
bound; actual graph decoding is included in unrank.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Class & Fresh count & Rank & Unrank & Working bits\\
\midrule
Directed & $F(k)x^6\log x$ & $F(k)x^7\log x$ &
 $F(k)x^7\log x$ & $O(F(k)x^4)$\\
Undirected & $F(k)x^5\log x$ & $F(k)x^7$ &
 $F(k)x^8$ & $O(F(k)x^4)$\\
\bottomrule
\end{tabular}
\end{center}
The directed ledger is Appendix~\suppref{sec:graph-cost-ledger}; the
undirected ledger is Appendix~\suppref{sec:ref-undirected-cost}.
The table retains the restrictions in the two theorem statements.
It asserts neither optimality nor a measured performance advantage.

Two facts help control the numerical costs. The actual tree, component
and background grades have exponential-in-weight cardinality, giving
$O(n)$-bit ordinals. Moreover, flat-word unranking searches first for
the next letter's weight and then for its ordinal within that grade.
For a selected weight $w$, exponential grade growth bounds the number
of threshold queries by $O(w)$; selected weights sum to $n$.
Lemma~\suppref{lem:weight-aware-unrank} therefore gives $O(n)$ queries in
total. This argument also applies to the background multiset's flat
component word. Recursive tree child lists require their own decoding
accounting because their aggregate weights can be quadratic.

The final slot matters for the order as well as the bound. Background
size is selected when that slot is reached in the full tuple; it is not
an additional outer index key. One weight convolution couples the
positive core and arbitrary background, and no separate dimension is
introduced for each component. Ranking an actual graph extracts its
intrinsic kernel and transports all decorations under one group
action; unranking expands the selected tuple and background.
Appendix~\suppref{sec:e6-complete-example} follows a four-vertex digraph
through this complete process, including preceding-kernel counts.

\subsection{Comparison under the same indexing contract}
\label{sec:main-e6-contract-comparison}
The finite-slot argument is a direct quantitative specialization of
classical orbit splitting and enumerative coding
\cite{glm97,gruner99,cover73,Kagey2024}.
This includes canonical prefix counts, not only total counts.
To see the connection with Goldberg--Jerrum's automorphism-weighted
core-decoration method \cite{GJ2000}, lift a prefix condition $P$
to all decorations whose canonical representative satisfies $P$.
For each joint weak type, its stabilizer fixes the whole numerical
fibre. Burnside's stabilizer weights consequently cancel the number
of types in the orbit, leaving exactly one increasing-letter count
per canonical weak type.
For a concrete warning, let a swap act on two-letter words over $a<b$.
The raw prefix condition $x_1=b$ selects $ba,bb$: the identity fixes
two of them and the swap fixes one, giving the noninteger average
$(2+1)/2$. The invariant condition $P(\operatorname{can}x)$ selects
only $bb$, whose fixed-point average is one. Thus the lift changes
which set is counted; it cannot be omitted.
The interval dynamic programme evaluates
these counts without listing letters and without a separate weight
coordinate for each slot. Thus the older framework can be adapted to
the canonical-prefix interface; its published sampling statement's
failure to mention that interface is not a novelty barrier.

The graph conclusions still require the intrinsic decomposition,
admissible alphabets, restriction translations and uniform bit costs
given here. Degree-capped tree indexing itself already has a uniform
polynomial antecedent \cite{MSN2019}; a degree cap is bounded by the
size after its input has been read. The independently derived
classical-synthesis cyclic baseline in
Proposition~\suppref{prop:bracelet-elementary-baseline} supplies the remaining
cycle and bracelet interface; it is not a theorem quoted from an older
paper. With these oracles the graph-level composition is explicit but
methodologically routine. A different
efficiently computable tree or graph order would also solve the
underlying existence problem for an index; reproducing a bespoke
order should not be used by itself as evidence of novelty.
We therefore present the full indexing theorem as a worked-out
consequence and adaptation of established methods, with explicit
resource guarantees, rather than claim a new finite-group indexing
principle or infer priority from the absence of an identical older
theorem statement. The sharper resource bounds improve the explicit
dense baseline, without a claim of superiority over every optimized
adaptation of the earlier methods.

Appendix~\suppref{sec:old-method-graph-contract} gives the actual cancellation
identity and the time/space formula in terms of the charged alphabet
oracles. It includes fresh preparation, actual input normalization and
final graph decoding, with a fixed number of resource coordinates.
This establishes a qualitative $F(k)\operatorname{poly}(n)$ baseline
in the same order and graph classes; the explicit exponents above need
their separate accounting.

One quantitative comparison can be made entirely explicit. For a
bracelet of total weight $N$ and ordinal bit length $B$, the elementary
coupled-matrix construction has threshold/rank cost $O(N^8B^2)$,
unrank cost $O(N^9B^3)$ and $O(N^6B)$ working bits. The sparse renewal
implementation proves $O(N^6B^2)$, $O(N^7B^3)$ and $O(N^4B)$,
respectively, under exactly the same order, weight and threshold
conventions. Both columns separately charge the same base-oracle and
input/output work. These savings are relative to that explicit dense
implementation, not lower bounds for the older literature.

Even the arbitrary-threshold requirement admits a short old-method
reduction. Every bracelet representative is a necklace representative.
For a threshold $w$, first find the greatest necklace $v$ strictly
below $w$, using ordinal-only \texttt{LargestNecklace}
\cite[author version, Algorithm~1]{SW2017}. Then the number below $w$
is the number below $v$, plus one exactly when $v$ itself is a valid
bracelet of the requested weight. If no such necklace exists, the rank
is zero. No actual alphabet is listed.

A more precise comparison is available for the earlier enclosure recurrence.
For a fixed threshold $v$, the anchor $i$ fixes the prefix $v_1\cdots v_i$,
while $x$ is the retained next letter. Its printed transition does not
depend on $i$ or $x$ \cite[Section~5, Lemmas~15--16]{AGPD2021full}.
The boundary factor $[xs>v]$ has only two nonzero profiles in
$s$, so all initial vectors lie in a space generated by $O(\ell)$
vectors. Propagate these vectors once, aggregate reset transitions by
prefix sums, and restore the two initially chosen letters through joint
weight polynomials. Proposition~\suppref{prop:shared-enclosing-compiler}
proves $O(N^6B^2)$ evaluation time and $O(N^4B)$ working bits for that
explicit shared recurrence. A correct old-method oracle satisfying
this interface would therefore match the sparse bounds, including
unrank after the same threshold reduction. The earlier coarse
interpolation bound is not evidence of a quantitative separation.

Evaluation and correctness must, however, be distinguished.
Appendix~\suppref{sec:bracelet-source-formula-audit}, ``Notes on an older
bracelet-ranking recurrence'', treats the older canonical-suffix
interface and a separately defined language of listed properties.
An exact residual-language repair resolves the two state-partition
witnesses, but has exponentially many states in the prescribed
suffix-first interface; this does not exclude aggregate counting or
other variable orders. Under ordinary finite-word lexicographic order,
the property-list language can both duplicate representatives and omit
entire periodic classes. The appendix characterizes its canonical image
and shows that a prefix-compatible test restores coverage while leaving
duplicates. The source's unequal-length comparison does not specify the
proper-prefix case, so this language analysis alone demonstrates no
incorrect output of the published cell recurrence. These observations
neither improve the sparse oracle's resource bounds nor separate it from
all adaptations of the older method.

The complete automaton construction also fits the older rank
decomposition directly. If $N_{\ge v}$ counts necklace classes whose
representative is at least $v$, and $M_{\ge v}$ counts those for which
both the representative and its reversed-class representative are at
least $v$, then the weak-right enclosure count is
$E_*(v)=N_{\ge v}-M_{\ge v}$. The rotational part of our coupled
automaton computes $M_{\ge v}$, and reflection fixed points give the
palindromic term. This is a concrete realization of the classical
decomposition, not a new orbit-counting principle. In particular, the
corrected high-level decomposition is completely realized within the
sparse bounds; the unrepaired object is the older anchored-cell
recurrence as an independent implementation. This distinction prevents
a circular comparison: using our computation of $M_{\ge v}$ is not
an independent proof that the older anchored-cell recurrence is correct.

\section{Further functional-digraph consequences}
\label{sec:main-functional-results}

Three supporting results sharpen the response to DPT: generation with
linear working \emph{bits}, constant amortized maintenance of an actual
graph array, and a classification of the largest irreducible roots in
the stated reduction system. Their output contracts differ. In particular,
the first two statements cannot be combined by retaining the stronger
output representation of one and the smaller space bound of the other.
The functional and partial-functional classes in this section allow loops.

\subsection{Linear delay with linear working bits}

\begin{theorem}[Compact functional generation]
\label{thm:main-functional-bits}
For $n\ge1$, connected functional digraphs, or all functional digraphs,
can be generated up to isomorphism with $O(n)$ full delay and $O(n)$
working bits on the deterministic $\Theta(\log(n+2))$-bit word RAM used
for static balanced-parenthesis navigation. The space includes the
current packed object, temporary candidates, navigation indices and
their construction workspace. An output exposes the packed object or
streams its $n$ outgoing targets in freshly assigned preorder labels.
The construction does not maintain an ordinary $n$-word target array
or persistent vertex labels across outputs. The empty graph is a
separate constant-time case.
\end{theorem}

The generator uses the listing order specified by its construction;
the claim is not a rank/unrank result or a prescribed adjacency-array
order. The proof of Theorem~\suppref{thm:linear-bit-functional} starts with
the balanced-parenthesis encodings of the rooted trees around each
cycle. The static navigation structure of Navarro--Sadakane supplies
parent, subtree-size and rank/select operations with linear construction
time and bits~\cite[Section~5.3]{NS2014}. Thus the scalar entries needed
by the DPT comparisons can be read without retaining an integer array.
Only constantly many candidate merges require full comparisons.

The additional space argument concerns the whole traversal. Alternating
entry/exit output removes the ancestor stack. Small-component indices
are built one at a time: a size-$s$ index uses
$O(s+\log(n+2))$ live bits, including physical-word registers, and this
workspace is reused. Carry and reset operations charge disjoint component
sizes whose sum is at most $n$. Rebuilding the static index after a
committed edit therefore preserves both claimed bounds.

Compact functional-graph representations are earlier results
\cite{Munro2012,Konyagin2016}; this statement concerns their compatibility
with a complete generator, including all gaps and temporary storage.
It does not claim an entropy-optimal leading constant. A subordinate
corollary also lists the cyclic arrangements of a \emph{given, already
ordered} packed tree multiset with linear full delay and bits
(Corollary~\suppref{cor:succinct-tree-necklaces}). Its weighted comparisons
use the constant-auxiliary-word necklace support in
Section~\suppref{sec:inplace-necklaces}; that support is not needed for the
theorem above and is not a separate headline novelty claim.

\subsection{A maintained graph array in constant amortized time}

Let $F_n$ and $P_n$ denote the numbers of isomorphism classes of
functional and partial-functional digraphs on $n$ vertices, respectively.
A partial function may have undefined values, represented by $-1$.
A target array stores the value of the partial function at each
current vertex. It is mutable: a visit gives access to the current
array, and later iterator steps may change its entries.

\begin{theorem}[Actual-array generation]
\label{thm:main-functional-array}
For $n\ge1$, all functional digraphs admit an iterator maintaining one
ordinary mutable outgoing-target array of length $n$, with total time
$O(n+F_n)$, full delay $O(n)$ and $O(n)$ working words. Partial functions
admit the same guarantees with $P_n$ in place of $F_n$. A visit exposes
the current array; copying it or reading all its entries costs an
additional $\Theta(n)$ per output. No connectedness restriction is
imposed. The empty object is a separate constant-time case.
\end{theorem}

The proof combines the classical word--cycle correspondence with
all-rotation Lyndon factorization~\cite{DK1982,BBK2024,BBIK2026}.
A Lyndon word is a nonempty word strictly smaller than each of its
nontrivial rotations; every word factors uniquely into a nonincreasing
sequence of Lyndon words. Take rooted-tree types as letters. Each
factor becomes a cycle of its rooted trees, and a repetition index
records powers of primitive cycles. During a rotation sweep, the tree
occurrences keep their physical array positions: only the arcs closing
factor boundaries are changed.
The linear event bound comes from the two factor stacks in the proof
of \cite[Theorem~3, p.~9]{BBIK2026}: every node of the left or right
Lyndon tree enters and leaves its stack at most once. For repetition
index $r$, one interval event changes only $r$ closing targets.
It does not copy the factor's interior. The companion spells out both
the stack transitions and their physical update order.

For example, with $a<b$, the rotations $abab$ and $baba$ factor as
$(ab)(ab)$ and $(b)(ab)(a)$. At repetition index one they represent
two and three graph components on the same four tree occurrences.
This explains both the useful local updates and why filtering this
iterator for connected outputs would not prove connected-only CAT.

Three charges are necessary: the combined initialization and boundary
work across all rotation blocks, rebuilding the unordered forests, and the repeated
physical copies when the repetition index varies. The second uses the
classical rooted-tree asymptotics~\cite{Otter1948,FS2009}; the third
requires a global weighted sum, not merely a CAT product rule.
The separate worst-gap argument sums the physical row sizes to $n$.
The partial-function extension splits an object into its sink forest
and functional part, updates both within the shared array, and includes
every restart cost. These arguments appear in
Theorem~\suppref{thm:rotation-all-functional-cat} and
Corollary~\suppref{cor:partial-adjacency-cat}.

Mapping-pattern CAT generation and conventional mutable representations
already occur in the Mart\'inez--Molinero framework
\cite{MM2003,MM2004,Molinero2005}. The assertion here is a complete
ordinary-word analysis of this particular array-maintenance construction,
not the first CAT generator for these objects. The source comparison
does not establish historical priority for the simultaneous contract.

\subsection{Every equality case of the reduction bound}

The following statement uses exactly the five loop-permitting reductions
of Section~\ref{sec:main-reduction-rules}. Recall that irreducible means
that none applies, and that a $(1,1)$ vertex cannot be suppressed when
its shortcut is already present. Unrestricted multigraph suppression
and the modified loopless system are different reduction systems.

\begin{theorem}[Complete equality classification]
\label{thm:main-functional-equality}
For $k\ge1$, irreducible graphs with $e_+(G)=k$ and $|V(G)|=4k$
are in component-preserving bijection, up to isomorphism, with
$k$-vertex functional digraphs $F$ of maximum indegree two.
For each $a\in V(F)$, attach $2-d^-_F(a)$ disjoint copies of three
new vertices $p,v,b$ and the four arcs
\[
        p\to v,\qquad v\to b,\qquad p\to b,\qquad b\to a.
\]
Expansion and extraction take $O(k)$ time and words on adjacency-list
inputs in the promised classes. The equality graphs can be generated
with $O(k)$ full delay and working words, with or without weak
connectedness.
\end{theorem}

The deficits sum to $k$, so expansion adds exactly $3k$ vertices and
$k$ branching vertices. The converse is the substantive direction.
Equality in the kernel's degree-charge bound forces exactly $k$
indegree-zero binary branches, each with one $(1,1)$ neighbour and its
already present shortcut. Their common targets are distinct. There
are no sinks; the remaining $k$ vertices form the functional anchor
$F$, and every other incidence is forced. These vertex classes are
intrinsic, which proves the isomorphism-class bijection. The bounded-
indegree connected functional catalogue is invoked directly, rather
than obtained by filtering partial functions, to prove the generation
claim. Complete details are in
Theorem~\suppref{thm:four-k-equality} and
Corollary~\suppref{cor:four-k-equality-generation}.

The bijection need not preserve automorphism groups:
\[
 |\operatorname{Aut}(G)|=|\operatorname{Aut}(F)|
                  \prod_{a\in V(F)}(2-d^-_F(a))!.
\]
For an arc entering a loop, the anchor has trivial automorphism group,
whereas its two identical gadgets at the source can be exchanged.
The resulting labelled counting formulas transfer classical binary-
mapping enumeration~\cite{CloutierHolden2010}; they are not new counting
principles. Degree bounds for cyclic phylogenetic generators are also
relevant antecedents~\cite{KLM2023}. The possible residual contribution
is the complete equality characterization for these five
collision-sensitive reductions. It neither asserts a universally
optimal $4k$ kernel nor improves the search over all smaller
irreducible roots.
The terminal parallel pair in the reversed, suppressed core is the
classical level-1 generator $G^1$ \cite{GBP2009}. Add source leaves to
$F$ until every old vertex has indegree two, reverse all arcs, and
replace each outdegree-zero vertex by $G^1$. This gives the whole core class.
The result is therefore a short reduction-specific
consequence, not a claim of a new generator family.

\section{Scope and further questions}
\label{sec:compact-outlook}

The generation and indexing results answer different computational
questions. A full-delay generator can use little working memory while
visiting every class, without ever knowing how many classes exist.
An index prepares numerical counts and supports direct access, but its
polynomial bit bound need not make it a competitive sequential
generator. The indexing order is specified by kernels and decorations;
it is not silently identified with either adjacency-array lexicographic
order or the order of the original DPT generator.

\paragraph{Contribution and attribution.}
The closest predecessors account for much of the architecture: mapping
patterns and recursive iterators; canonical construction and reverse
search; finite kernels with tree decorations; group-action splitting;
and count-based indexing. Dynamic strings and tree isomorphism also
precede the batch construction. The graph-specific conclusions proved
here require additional compatibility arguments: the actual canonical
parent, exact-size continuation, all initialization and exhaustion gaps,
implicit alphabet costs, incidence-compatible reversals, and the
combination with an unrestricted background. Those combined statements
are the appropriate objects for comparison with prior work. The source
audit does not establish historical priority or optimality.

The same-contract comparison sharpens this assessment. A short
positive-core/background specialization already gives exact-excess
generation with quadratic full delay and linear space in the possibly
disconnected class. Its two elementary reductions have a loose $7k$
root bound. The nearly linear bound and the connected quadratic
variant are therefore the relevant residual E4 comparisons.
The $O_k(n\log^3(n+2))$ delay and $O_k(n\log^2(n+2))$ space bounds
use an explicit deterministic specialization of the 1998
Alstrup--Brodal--Rauhe string interface \cite{ABR1998}.
This strengthens the present implementation while narrowing its
attribution: the improved backend is old; the graph queries and
their full-delay composition are the additional arguments assessed here.
A separate application of Nishimoto et al.\ also meets the same
host-preparation budget \cite{Nishimoto2016}; the numerical graph
bound therefore does not depend on a unique new string technique.
The contracted-ray bijection, alternating output and background-fibre
composition are elementary reductions; the complete fast child queries
and cap-compatible continuations require the additional proofs here.
The selected-leaf annotation and adaptive second batch implement the
full-parent-code queries used here. An old-leaf trial can have another
realization with the inserted leaf in the canonical deletion orbit;
it does not establish universal necessity of this implementation.

For E6 the classical split/count/code architecture can actually supply
canonical prefixes and an exponent independent of the number of slots.
Together with explicitly verified component closures it yields the
qualitative graph index. We therefore treat that existence theorem as
a fully worked-out adaptation and synthesis. The precise directed
decomposition, restriction translations and sharp cost ledgers remain
content to assess, but the absence of an identical older statement is
not evidence of a new general indexing capability. The sparse bracelet
analysis improves the explicit dense baseline. A shared-transfer
evaluation of the older recurrence matches those numerical budgets
under its stated algebraic interface, but an independent correct
implementation of its anchored cells with those bounds remains
unestablished. The scoped suffix-state obstruction and the classical
periodic-omission corollary do not change the sparse bounds or exclude
other aggregate counting adaptations. The high-level rank decomposition
is already realized by the complete automaton construction.
The compact-bit and mutable-array functional results are
complementary resource syntheses. The $4k$ equality classification is a
routine structural consequence for the specified reductions, with an
explanatory role rather than an independent novelty claim.

\paragraph{Sharper generation bounds.}
The general target of $O_k(n)$ full delay with $O_k(n)$ working words
remains open within these constructions. The nearly linear theorem
uses additional polylogarithmic space and does not impose weak
connectedness. A more precise connected-case obstacle is now visible.
The preferred-ray query in Appendix~\suppref{sec:de4-connected-rays} must
compare fork candidates at many different lengths of one source chain.
The proved batch lemma handles constant-size edits of a common host;
it does not cover those unbounded unary extensions.

A promising further primitive would share one long unary run among
all candidates, together with the deletion of the actual canonically
selected source leaf. Increasing a heavy child's size keeps it last in
the size-first child order, suggesting short shared descriptions.
The tied-source cases, complete parent comparison and resulting
full-delay composition still require proof. We do not extend the
connected theorem on the basis of this observation. Other unresolved
generation contracts include strong connectivity, prescribed component
count in the same small-space traversal, and uniform CAT under
simultaneously supplied height and degree restrictions.

\paragraph{Sharper indexing and implementation.}
The parameter-independent polynomial degrees are explicit but
conservative. Reducing them, or the parameter factor, is a separate
algorithmic problem. So is indexing in an externally prescribed graph
order. The background extension covers arbitrary tree and unicyclic
components under $\kappa$, but does not address fixed net excess with
unrestricted cancellation. The same-contract baselines above address
qualitative adaptations of the older bracelet and kernel methods.
The remaining bracelet comparison requires changing the counting
organization, not just adding polynomially many deterministic match
states to the literal canonical-suffix tree. Its exact residual repair
has exponentially many states even for a fixed four-letter alphabet
and one retained letter. Promising alternatives include aggregate
symbolic recurrences or counting noncanonical words followed by a
period or orbit correction. Such a construction must prove both the
new semantic invariant and its numerical costs. The complete independent
automaton proof used here already supplies one polynomial route.

\paragraph{Implementation status.}
The optimized nearly linear generator and a general-parameter graph
index have not been implemented. Small reference implementations do not
establish the quantitative time and workspace bounds; those claims rely
on the explicit proofs and cost ledgers in the technical companion.
The present paper states the main hypotheses, output contracts,
conclusions and proof ideas, and its literature review explains the
relevant prior answers independently of that companion.

No formal proof-assistant verification is claimed.
Reference implementations and recorded checks are available in the
\href{https://github.com/nuuttikuosa/mathematics-research-artifacts/tree/functional-digraphs-r22/functional-digraphs}{versioned reproduction package}.

The supporting results have distinct roles. Appendix~\suppref{sec:linear-bit-functional}
gives the linear-bit contract; Appendix~\suppref{sec:inplace-necklaces}
supplies only the in-place support needed for its fixed-tree-multiset
corollary. Appendix~\suppref{sec:rotation-adjacency-cat} proves actual-array
CAT and its partial-function extension. Appendix~\suppref{sec:four-k-equality}
classifies every equality case of the stated $4k$ reduction bound.
Their elementary primitives, generic generation frameworks and transferred
binary-mapping counts are credited to earlier literature. The possible
residual contributions concern the proved resource combinations;
the reduction-specific equality characterization has an explanatory
role. There is no separate priority claim for each numbered result.
\label{page:main-end}

\clearpage
\phantomsection\addcontentsline{toc}{section}{References}
\label{sec:main-references}

\end{document}